\documentclass[11pt]{article}

\usepackage{graphicx}
\usepackage{amsmath}
\usepackage{amsthm}

\usepackage{amsfonts}
\usepackage{amssymb}
\usepackage{fullpage}
\usepackage{color}
\usepackage{latexsym}

\usepackage{float}
\usepackage{enumitem}

\floatstyle{ruled}
\newfloat{algorithm}{htb}{loa}
\floatname{algorithm}{Algorithm}
\newcounter{algline}
\newcount\algdepth
\newenvironment{algorithmic}[1][1]{\small\setcounter{algline}{0}\algdepth=0\par\setlength{\parindent}{0pt}}{\par}
\newcommand{\STATE}{\par\stepcounter{algline}\hangindent=\dimexpr 2em+\algdepth em\relax\hangafter=1\makebox[2em][r]{\thealgline:\ }\hspace*{\algdepth em}\ignorespaces}
\newcommand{\REQUIRE}{\par\textbf{Input: }\ignorespaces}
\newcommand{\ENSURE}{\par\textbf{Output: }\ignorespaces}
\newcommand{\FOR}[1]{\STATE\textbf{for} #1 \textbf{do}\advance\algdepth by 1\relax}
\newcommand{\ENDFOR}{\par\advance\algdepth by -1\relax}
\newcommand{\IF}[1]{\STATE\textbf{if} #1 \textbf{then}\advance\algdepth by 1\relax}
\newcommand{\ELSIF}[1]{\par\advance\algdepth by -1\relax\STATE\textbf{else if} #1 \textbf{then}\advance\algdepth by 1\relax}
\newcommand{\ELSE}{\par\advance\algdepth by -1\relax\STATE\textbf{else}\advance\algdepth by 1\relax}
\newcommand{\ENDIF}{\par\advance\algdepth by -1\relax}
\newcommand{\RETURN}{\textbf{return }\ignorespaces}

\usepackage{multirow}

\usepackage[utf8]{inputenc}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{observation}[theorem]{Observation}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\calB}{\mathcal B}
\newcommand{\tr}{\mathrm{tr}}

\newcommand{\C}{{\mathcal{C}}}

\renewcommand{\P}{{\mathcal{P}}}

\newcommand{\I}{{\mathcal{I}}}

\newcommand{\eps}{\varepsilon}
\newcommand{\f}{\varphi}
\newcommand{\seg}[1]{\overline{#1}}

\title{The Minimum Dominating Set Problem on Bipartite Circle Graphs:\\Complexity, Approximation, and Parameterized Algorithms\thanks{A preliminary version of this work appeared as ``Dominating Set in Bipartite Circle Graphs'' in the Proceedings of the 38th Canadian Conference on Computational Geometry (CCCG 2026), pp.~91--98~\cite{Abu-Affash2026}. }}
\author{ A. Karim Abu-Affash\thanks{Software Engineering Department, Shamoon College of Engineering, Beer-Sheva, Israel, {\tt abuaa1@sce.ac.il}.}
\and
Paz Carmi\thanks{The Stein Faculty of Computer and Information Science, Ben-Gurion University, Beer-Sheva, Israel, {\tt carmip@bgu.ac.il}. }
\and
Joseph S. B. Mitchell\thanks{Department of Applied Mathematics and Statistics, Stony Brook University, Stony Brook, NY, USA, {\tt joseph.mitchell@stonybrook.edu}. }
}

\date{}

\ifdefined\pdfmapfile\pdfmapfile{+cm.map}\pdfmapfile{+cmextra.map}\pdfmapfile{+latxfont.map}\pdfmapfile{+symbols.map}\fi
\begin{document}
\maketitle

\begin{abstract}
A circle graph is the intersection graph of chords of a circle. We study the minimum dominating set (MDS) problem on bipartite circle graphs, whose chord representations consist of two families of pairwise non-crossing chords. We prove NP-completeness of the decision problem by a reduction from Planar Monotone 3-SAT. Consequently, the problem admits no fully polynomial-time approximation scheme (FPTAS) unless $\mathrm{P}=\mathrm{NP}$. We give an exact dynamic program for one-sided domination, solvable up to budget $K$ in $O((K+1)N^2)$ time, yielding a $2$-approximation in $O((\OPT+1)N^2)$ time, where $N$ is the number of chords and $\OPT$ is the minimum dominating-set size. We also establish a local-search PTAS using a planar exchange graph, and an EPTAS by combining this analysis with first-order model checking. Thus, unless $\mathrm{P}=\mathrm{NP}$, our EPTAS achieves the strongest possible type of approximation scheme. We present a deterministic exact algorithm parameterized by the solution size $k$, with running time $O((k+1)N^2+2^{19k}kN)$ for a supplied chord model. Its main ingredients are an anchor decomposition into monochromatic bundles, monotone domination traces, covering certificates, and a linear-size 2-SAT encoding per inequality. Finally, we show that a bounded nesting depth $d$ in either color class yields a treewidth of at most $3d$ and an exact algorithm running in $2^{O(d)}N^{O(1)}$ time. Thus, bipartite circle graphs retain NP-hardness but admit both efficient approximation and single-exponential fixed-parameter algorithms, in contrast to the APX-hardness and parameterized hardness on general circle graphs.
\end{abstract}


%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Introduction}
Given a graph $G = (V,E)$, a subset $D$ of $V$ is a \emph{dominating set} of $G$ if every vertex in $V \setminus D$ is adjacent to at least one vertex of $D$.
The \emph{minimum dominating set} (MDS) problem is to compute a dominating set $D$ of minimum cardinality.
The MDS problem is fundamental in the field of graph theory. The problem has real-world applications in network design, facility location, and the analysis of social networks~\cite{Wu1999, Corcoran2021, Haynes2017, Czuba2025, Kelleher1988}. It has been shown that the MDS problem is NP-hard on general graphs~\cite{Garey1979}, as are many other variants of domination, including total dominating set, connected dominating set, independent dominating set, and dominating clique~\cite{Cockayne1980, Garey1979, Goddard2013}. All of these variants, except for independent dominating set, are also NP-hard on chordal graphs~\cite{Brandstadt1987, Booth1982, Farber1982, Laskar1983, Lasker1984}. For a summary of the complexity of these variants on other classes of graphs, see Table~1 in~\cite{Corneil1984}.

A \emph{circle graph} $G=(V,E)$ is the intersection graph of a set $\C$ of chords in a circle, such that each vertex $v \in V$ uniquely corresponds to a chord, and there is an edge $(u,v) \in E$ if and only if the two chords corresponding to $u$ and $v$ intersect. $\C$ is called a \emph{chord intersection model} of the circle graph $G$. Equivalently, an \emph{interval model} of $G$ is a set $\I$ of intervals located on a horizontal line $L$, such that the vertices of $V$ uniquely correspond to the intervals of $\I$, and two vertices in $V$ are adjacent if and only if the corresponding intervals intersect, i.e., overlap, but neither contains the other. A chord model can be converted to the corresponding interval-overlap model and vice versa by cutting the circle at a point and preserving the cyclic endpoint order; see, e.g.,~\cite{Gavril1973}. Circle graphs can be recognized in linear time~\cite{PaulRutter2026}. Since our algorithms exploit the geometric representation directly, we formulate them in terms of a supplied chord or interval model. Throughout the paper, we assume, without loss of generality, that all chord endpoints are distinct. Thus, two chords intersect if and only if their endpoints alternate along the circle. In the interval model, intersection always refers to proper overlap.

Circle graphs have been extensively studied in the literature~\cite{Bousquet2014, Damian-Iordache2002, Damian2006, Gavril1973, Keil1993, PaulRutter2026}.
Many problems that are NP-hard in general graphs become solvable in polynomial time when restricted to circle graphs, including maximum clique and maximum independent set~\cite{Gavril1973}, minimum feedback vertex set~\cite{Gavril2008}, and dominating clique~\cite{Keil1993}. On the other hand, some problems remain NP-hard in circle graphs, such as Hamiltonian cycle~\cite{Damaschke1989}, minimum clique cover~\cite{Keil2006}, and $k$-coloring for $k \ge 4$~\cite{Unger1988}.

Determining the complexity of the MDS problem in circle graphs was first raised by Johnson~\cite{Johnson1985} in 1985. This question remained open until Keil~\cite{Keil1993} proved in 1993 that the MDS problem is NP-complete. Later, Damian and Pemmaraju~\cite{Damian-Iordache2002} provided a $(2 + \eps)$-approximation scheme for the problem and proved that it is APX-hard~\cite{Damian2006}. Finally, Bousquet et al.~\cite{Bousquet2014} showed that the MDS problem in circle graphs is $W[1]$-hard when parameterized by the size of the solution.

In this paper, we assume that $\C$ consists of
chords colored red and blue, such that no two chords of the same color intersect; see Figure~\ref{fig:example}(a). Hence, the resulting circle graph is \emph{bipartite}. Moreover, we also use the interval model. That is, the intervals in $\I$ are partitioned into two sets: a set $\I_R$ of red intervals corresponding to the red chords of $\C$ and a set $\I_B$ of blue intervals corresponding to the blue chords of $\C$.
For ease of presentation, we represent the intervals of $\I_R$ as red curves below the line $L$ and the intervals of $\I_B$ as blue curves above $L$. An example of a chord intersection model $\C$ of a bipartite circle graph and its corresponding interval model $\I$ is given in Figure~\ref{fig:example}.
\begin{figure}[htb]
    \centering
    \includegraphics[width=0.9\textwidth]{example.pdf}
    \caption{ (a) A chord intersection model $\C$ of a bipartite circle graph. (b) Its corresponding interval model $\I$.}
\label{fig:example}
\end{figure}

From a geometric viewpoint, a bipartite circle graph is represented by two families of pairwise non-crossing chords. In the interval model, each color class is therefore a family in which intervals are either disjoint or nested, while adjacency is determined by proper overlap between opposite colors. This structure is central to our algorithms: the dynamic program exploits the endpoint order and the non-crossing property within one color class, and the PTAS relies on a planar exchange graph derived from the same geometry. Bipartite circle graphs are also closely related to planar graphs: de Fraysseix~\cite{deFraysseix1984} proved that a bipartite graph is a circle graph if and only if it is the fundamental graph of a connected planar multigraph (allowing loops and parallel edges), that is, its two color classes correspond to the edges of a spanning tree $T$ of the multigraph and to the remaining edges, where a tree edge and a non-tree edge $e$ are adjacent if and only if the tree edge lies on the unique cycle of $T\cup\{e\}$.

\paragraph{Our Contributions.}
Let $N$ be the total number of chords.
\begin{enumerate}
\item We prove NP-completeness of the decision problem (Section~\ref{sec:hardness}) via a reduction from Planar Monotone 3-SAT that handles both two- and three-literal clauses.
\item We give a cubic-time $2$-approximation (Section~\ref{sec:approxAlg}) using an exact algorithm for one-sided domination. A budget-sensitive implementation solves one-sided domination up to budget $K$ in $O((K+1)N^2)$ time. By doubling the budget, the $2$-approximation also runs in $O((\OPT+1)N^2)$ time, where $\OPT$ denotes the minimum dominating-set size.
\item We establish a local-search PTAS with running time $N^{O(1/\eps^2)}$ using a planar exchange graph (Section~\ref{sec:PTAS}). Moreover, we show that first-order model checking gives an EPTAS for the same local-search framework.
\item We give a direct, deterministic single-exponential algorithm running in $O((k+1)N^2+2^{19k}kN)$ time for a supplied chord representation (Section~\ref{sec:FPT}). In contrast to the parameterized hardness on general circle graphs, the dependence on the solution size is confined to a single-exponential factor. The initial approximate solution provides the anchor for the bundle decomposition; the budget-sensitive dynamic program improves the polynomial term.
\item We show that if either color class has nesting depth at most $d$, then the graph has treewidth at most $3d$, and MDS can be solved exactly in $2^{O(d)}N^{O(1)}$ time (Section~\ref{sec:nesting}).
\end{enumerate}

\paragraph{Relation to general results.}
Some of the algorithmic questions on bipartite circle graphs can also be answered by general techniques, and we explain how our results relate to them.

\emph{Approximation schemes.}
The planar-support theorem of Raman and Ray~\cite{RamanRay2018,RamanRay2020} can be used to derive a PTAS for MDS on bipartite circle graphs.
Moreover, since bipartite circle graphs exclude $K_3$, which is a permutation graph, they have bounded twin-width~\cite{HlinenyPokryvka2022}.
Combining local search with first-order model checking~\cite{TwinWidthI} yields an EPTAS.
Our analysis provides a direct geometric construction of a planar exchange graph, exploiting the non-crossing structure of the two color classes (Section~\ref{sec:LocalityCondition}).

\emph{Parameterized complexity.}
By the effective preservation of bounded twin-width under first-order transductions~\cite{TwinWidthI}, a bounded-width contraction sequence for a bipartite circle graph can be computed in polynomial time from the interval-like representation of Hlin\v{e}n\'y and Pokr\'yvka~\cite{HlinenyPokryvka2022}. Together with the algorithm of Bonnet et al.~\cite{TwinWidthIII}, this also implies a single-exponential FPT algorithm for MDS.
In contrast, our algorithm in Section~\ref{sec:FPT} avoids the twin-width machinery and achieves an explicit running time of $O((k+1)N^2+2^{19k}kN)$ using geometric decompositions and 2-SAT.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{NP-Hardness} \label{sec:hardness}
In this section, we prove that the MDS problem on bipartite circle graphs is NP-hard.
More precisely, we prove that, given a bipartite circle graph $G=(V,E)$ and an integer $k$, it is NP-complete to determine whether there exists a dominating set of $G$ of size at most $k$. Membership in NP is clear. The hardness proof is by a reduction from \emph{Planar Monotone 3-SAT}, which is known to be NP-hard~\cite{deBerg2012}.

A formula in conjunctive normal form with at most three literals per clause is \emph{monotone} if each clause consists of only positive or only negative literals. The incidence graph of a formula $\f$ is a bipartite graph $G_\f$, such that each variable and each clause in $\f$ is a vertex in $G_\f$, and there is an edge between a variable $x_i$ and a clause $C_j$ if and only if $x_i$ or its negation $\seg{x_i}$ appears in $C_j$.
If $G_\f$ is planar, then $\f$ is called a planar formula.

Given a planar monotone formula $\f$, a \emph{monotone rectilinear representation} of $\f$ is a rectilinear representation where (i) the variables are drawn as axis-aligned rectangles arranged along a horizontal line $l$, (ii) all positive clauses are drawn as axis-aligned rectangles and lie on one side (above) of $l$, (iii) all negative clauses are drawn as axis-aligned rectangles and lie on the other side (below) of $l$, and (iv) the edges connecting the variables to the clauses are drawn as vertical segments, called \emph{legs}. See Figure~\ref{fig:PM3SAT} for an example. Planar Monotone 3-SAT is NP-hard even when such a representation is given as part of the input~\cite{deBerg2012}.

We may assume that each clause contains two or three literals and that these literals belong to distinct variables. Indeed, repeated literals can be removed, and a clause with a single literal fixes the value of its variable, so such clauses can be eliminated by unit propagation; both operations only delete parts of the representation. If an empty clause is produced, we output a fixed NO instance, namely a single isolated vertex with a budget of zero. If no clauses remain, we may output a fixed YES instance. We note that clauses with two literals cannot be avoided: every planar monotone formula in which each clause contains exactly three distinct variables is satisfiable~\cite{Pilz2019}, whereas the problem is NP-complete when clauses with two and with three literals are allowed~\cite{deBerg2012,Darmann2016}.

\begin{figure}[htb]
    \centering
    \includegraphics[width=0.55\textwidth]{PM3SAT-rev.pdf}
    \caption{An example of a monotone rectilinear representation of a planar monotone formula with four variables, two positive clauses, and two negative clauses.}
    \label{fig:PM3SAT}
\end{figure}

Let $\f$ be a planar monotone 3-SAT formula defined on the variables $x_1,\dots,x_n$, ordered from left to right along $l$, and the clauses $C_1,\dots,C_m$, together with its monotone rectilinear representation. Let $m_3$ be the number of clauses with three literals. We show how to construct, in polynomial time, a set of bicolored intervals $\I$ on a horizontal line $L$ (corresponding to a bipartite circle graph $G$), such that $G$ has a dominating set of size at most $k=2n+2m_3$ if and only if $\f$ is satisfiable. We draw the blue intervals as curves above $L$ and the red intervals as curves below $L$. For an interval $I$, let $s(I)$ and $e(I)$ denote its left and right endpoints, respectively.

The set $\I$ consists of \emph{gadgets}, each of which is a set of six intervals forming an induced cycle of length six in $G$, and of \emph{connectors}, which are single intervals connecting the gadgets. Two vertices of a 6-cycle are called \emph{opposite} if their distance along the cycle is three.

\begin{observation}\label{obs:C6}
Two vertices of a 6-cycle dominate the cycle if and only if they are opposite.
\end{observation}
\begin{proof}
Each vertex dominates exactly three vertices of the cycle, namely itself and its two neighbors. Thus, two vertices dominate all six vertices if and only if their closed neighborhoods are disjoint, i.e., if and only if their distance is three.
\end{proof}

\paragraph{Variable Gadget.}
For each variable $x_i$, we create a gadget $A_i$ consisting of three red intervals $r_i,u_i^1,u_i^3$ and three blue intervals $b_i,u_i^2,u_i^4$, whose endpoints appear on $L$ in the order
\[
s(r_i),\ s(u_i^1),\ s(b_i),\ s(u_i^2),\ e(u_i^1),\ s(u_i^3),\ e(u_i^2),\ s(u_i^4),\ e(u_i^3),\ e(r_i),\ e(u_i^4),\ e(b_i);
\]
see Figure~\ref{fig:variable}. Hence, $A_i$ induces the 6-cycle $(r_i,b_i,u_i^1,u_i^2,u_i^3,u_i^4)$. By Observation~\ref{obs:C6}, the sets of two intervals of $A_i$ that dominate $A_i$ are exactly $\{r_i,u_i^2\}$, $\{b_i,u_i^3\}$, and $\{u_i^1,u_i^4\}$. We associate the set $\{r_i,u_i^2\}$ with the assignment $x_i=T$ and the set $\{b_i,u_i^3\}$ with the assignment $x_i=F$.

Let $Z_i^+$ be the open segment of $L$ between $s(r_i)$ and $s(u_i^1)$, and let $Z_i^-$ be the open segment of $L$ between $e(u_i^4)$ and $e(b_i)$. Notice that $r_i$ is the only interval of $A_i$ that contains points of $Z_i^+$, and $b_i$ is the only interval of $A_i$ that contains points of $Z_i^-$. The positive clauses containing $x_i$ will be connected to $A_i$ inside $Z_i^+$, and the negative clauses containing $\seg{x_i}$ will be connected to $A_i$ inside $Z_i^-$.
We place the gadgets $A_1,A_2,\dots,A_n$ on $L$ from left to right, such that they are pairwise disjoint.
\begin{figure}[htb]
    \centering
    \includegraphics[width=0.46\textwidth]{variable-rev.pdf}
    \caption{The gadget $A_i$ of a variable $x_i$. The positive clauses are connected inside $Z_i^+$, and the negative clauses are connected inside $Z_i^-$.}
    \label{fig:variable}
\end{figure}

\paragraph{Positive Clauses with Two Literals.}
For each positive clause $C_j=(x_p\vee x_q)$, where $p<q$, we create one blue connector $g_j$ whose left endpoint lies in $Z_p^+$ and whose right endpoint lies in $Z_q^+$; see Figure~\ref{fig:clause}(a).

\paragraph{Positive Clauses with Three Literals.}
For each positive clause $C_j=(x_p\vee x_q\vee x_t)$, where $p<q<t$, we create a gadget $A'_j$ consisting of three red intervals $z_j,z'_j,w_j^2$ and three blue intervals $y_j,w_j^1,w_j^3$, all located inside $Z_q^+$, whose endpoints appear on $L$ in the order
\[
s(z_j),\ s(y_j),\ s(w_j^1),\ e(z_j),\ s(w_j^2),\ e(w_j^1),\ s(w_j^3),\ e(w_j^2),\ s(z'_j),\ e(w_j^3),\ e(y_j),\ e(z'_j);
\]
see Figure~\ref{fig:clause}(b). Hence, $A'_j$ induces the 6-cycle $(y_j,z_j,w_j^1,w_j^2,w_j^3,z'_j)$. In addition, we create two blue connectors $g_j$ and $g'_j$, such that
\begin{itemize}
    \item the left endpoint of $g_j$ lies in $Z_p^+$ and its right endpoint lies between $s(z_j)$ and $s(y_j)$; and
    \item the left endpoint of $g'_j$ lies between $e(y_j)$ and $e(z'_j)$ and its right endpoint lies in $Z_t^+$.
\end{itemize}
\begin{figure}[htb]
    \centering
    \includegraphics[width=0.6\textwidth]{clause2.pdf}
    \caption{(a) A gadget of a positive clause $C_j=(x_p\vee x_q)$. (b) A gadget of a positive clause $C_j=(x_p\vee x_q\vee x_t)$. Only the interval $r_i$ of each variable gadget $A_i$ is shown.}
    \label{fig:clause}
\end{figure}

\paragraph{Negative Clauses.}
The negative clauses are treated symmetrically by exchanging the two colors and replacing $r_i$ and $Z_i^+$ with $b_i$ and $Z_i^-$ for every $i$. That is, the connectors of a negative clause are red, their endpoints are in the segments $Z_i^-$, and the gadget $A'_j$ of a negative clause $C_j=(\seg{x_p}\vee\seg{x_q}\vee\seg{x_t})$ is located inside $Z_q^-$, where $z_j,z'_j,w_j^2$ are blue and $y_j,w_j^1,w_j^3$ are red.

\paragraph{The Order Inside the Segments.}
Inside each segment $Z_i^+$, we place the endpoints of the connectors and the clause gadgets in the left-to-right order in which the legs of the corresponding positive clauses meet the rectangle of $x_i$, such that the clause gadgets are pairwise disjoint and an endpoint of a connector is contained in a clause gadget only if both belong to the same clause. The connectors of a clause can then be drawn in a sufficiently small neighborhood of its legs and its rectangle. For a three-literal clause, split the middle leg into two adjacent paths, one joining the left leg and one joining the right leg, with their endpoints in the two ports of the clause gadget. These paths are disjoint and preserve the order of the other legs at the variable rectangles. Since the representation of $\f$ has no crossings, no two blue connectors intersect. We order the segments $Z_i^-$ in the same way according to the negative clauses, and thus no two red connectors intersect. Figure~\ref{fig:reduction} shows the construction of $\I$ corresponding to the formula in Figure~\ref{fig:PM3SAT}.
\begin{figure}[htb]
    \centering
    \includegraphics[width=0.85\textwidth]{reduction-rev.pdf}
    \caption{The intervals created by the reduction from the formula in Figure~\ref{fig:PM3SAT}. The intervals $r_i$, $b_i$ and the connectors are drawn thick. Blue and red connectors may intersect each other.}
    \label{fig:reduction}
\end{figure}

The final set $\I$ contains $6n+8m_3+(m-m_3)$ intervals and is constructed in polynomial time.

\begin{lemma}\label{lemma:properties}
The set $\I$ satisfies the following properties.
\begin{enumerate}
    \item Intervals of two different gadgets do not intersect.
    \item The intervals of the gadgets that intersect the connector $g_j$ of a positive clause $C_j=(x_p\vee x_q)$ are exactly $r_p$ and $r_q$.
    \item For a positive clause $C_j=(x_p\vee x_q\vee x_t)$, the intervals of the gadgets that intersect $g_j$ are exactly $r_p$, $r_q$, and $z_j$, and those that intersect $g'_j$ are exactly $z'_j$, $r_q$, and $r_t$.
    \item The symmetric statements, with $b_i$ instead of $r_i$, hold for the negative clauses.
    \item No two intervals of the same color intersect.
\end{enumerate}
\end{lemma}
\begin{proof}
The variable gadgets are pairwise disjoint, and so are the clause gadgets. Moreover, each clause gadget is located inside a segment $Z_i^+$ or $Z_i^-$, and every interval of a variable gadget either contains this segment or is disjoint from it. This proves Property~1.

An interval intersects a connector $g$ if and only if it contains exactly one endpoint of $g$. The two endpoints of a connector of a positive clause lie in two segments $Z_i^+$ and $Z_{i'}^+$ with $i\neq i'$, and no interval of a gadget contains points from both segments. Therefore, the intervals of the gadgets that intersect $g$ are exactly those that contain an endpoint of $g$. The only interval of a variable gadget containing a point of $Z_i^+$ is $r_i$. By construction, the only endpoints of connectors that are contained in an interval of a clause gadget are the right endpoint of $g_j$, which is contained only in $z_j$, and the left endpoint of $g'_j$, which is contained only in $z'_j$. This proves Properties~2 and~3, and Property~4 is symmetric.

Finally, two intervals of the same color do not intersect if they belong to the same gadget, by the definition of the gadgets; if they belong to different gadgets, by Property~1; if exactly one of them is a connector, by Properties~2--4; and if both of them are connectors, by the order inside the segments. This proves Property~5.
\end{proof}

By Property~5 of Lemma~\ref{lemma:properties}, the intersection graph $G$ of the intervals in $\I$ is a bipartite circle graph.

\begin{lemma}\label{lemma:reduction}
     $\f$ is satisfiable if and only if $G$ has a dominating set of size at most $k=2n+2m_3$.
\end{lemma}
\begin{proof}
Suppose that $\f$ is satisfiable, and consider a satisfying assignment. We construct a dominating set $D$ of $G$ as follows.
\begin{enumerate}
    \item[(1)] For each variable $x_i$, we add $\{r_i,u_i^2\}$ to $D$ if $x_i=T$, and $\{b_i,u_i^3\}$ if $x_i=F$.
    \item[(2)] For each positive clause $C_j=(x_p\vee x_q\vee x_t)$, if $x_p=T$ or $x_q=T$, then we add $\{z'_j,w_j^1\}$ to $D$. In this case, $g_j$ is dominated by $r_p$ or $r_q$, and $g'_j$ is dominated by $z'_j$. Otherwise, $x_t=T$, and we add $\{z_j,w_j^3\}$ to $D$. In this case, $g_j$ is dominated by $z_j$, and $g'_j$ is dominated by $r_t$.
    \item[(3)] For each negative clause with three literals, we proceed symmetrically.
\end{enumerate}
The set $D$ contains exactly $2n+2m_3$ intervals. In each gadget, the two selected intervals are opposite, and thus they dominate the gadget by Observation~\ref{obs:C6}. The connectors of the clauses with three literals are dominated by (2) and (3). The connector of a positive clause $(x_p\vee x_q)$ is dominated by $r_p$ or $r_q$, since $x_p=T$ or $x_q=T$, and the connector of a negative clause with two literals is dominated symmetrically. Therefore, $D$ is a dominating set of $G$.

\medskip
Conversely, suppose that $G$ has a dominating set $D$ of size at most $k$. By Lemma~\ref{lemma:properties}, the intervals $u_i^1,u_i^4$ of each variable gadget $A_i$ and the intervals $y_j,w_j^2$ of each clause gadget $A'_j$ do not intersect any interval outside their gadget. In $A_i$, the interval $u_i^1$ can be dominated only by $b_i,u_i^1,u_i^2$, and the interval $u_i^4$ can be dominated only by $u_i^3,u_i^4,r_i$. In $A'_j$, the interval $y_j$ can be dominated only by $z_j,y_j,z'_j$, and the interval $w_j^2$ can be dominated only by $w_j^1,w_j^2,w_j^3$. Since in both cases the two sets are disjoint, $D$ contains at least two intervals of each gadget. There are $n+m_3$ gadgets and $|D|\le 2(n+m_3)$. Hence, $D$ contains exactly two intervals of each gadget and \emph{no connector}.

By Property~1 of Lemma~\ref{lemma:properties}, the only neighbors of the intervals of a gadget outside the gadget are connectors. Since $D$ contains no connector, each gadget is dominated by its own two intervals of $D$, which are opposite by Observation~\ref{obs:C6}. In particular, $D$ contains at most one of $r_i,b_i$, for each variable $x_i$, and at most one of $z_j,z'_j$, for each clause $C_j$ with three literals.

We assign $x_i=T$ if $r_i\in D$, and $x_i=F$ otherwise. We show that this assignment satisfies $\f$. Recall that each connector is dominated by an interval of a gadget, since $D$ contains no connector.
\begin{itemize}
    \item Let $C_j=(x_p\vee x_q)$ be a positive clause. By Lemma~\ref{lemma:properties}, $g_j$ is dominated by $r_p$ or $r_q$. Thus, $x_p=T$ or $x_q=T$.
    \item Let $C_j=(x_p\vee x_q\vee x_t)$ be a positive clause. If $z_j\notin D$, then $g_j$ is dominated by $r_p$ or $r_q$. Otherwise, $z'_j\notin D$, and $g'_j$ is dominated by $r_q$ or $r_t$. In both cases, at least one of $x_p,x_q,x_t$ is assigned true.
    \item Let $C_j$ be a negative clause. By the symmetric argument, $b_i\in D$ for some variable $x_i$ of $C_j$. Thus, $r_i\notin D$ and $x_i=F$, which satisfies $C_j$.
\end{itemize}
Therefore, $\f$ is satisfiable.
\end{proof}

The following theorem summarizes the result of this section.
\begin{theorem} \label{thm:hardness}
The decision version of MDS on bipartite circle graphs is NP-complete.
\end{theorem}

\begin{corollary}\label{cor:fptas}
Unless $\mathrm{P}=\mathrm{NP}$, the MDS problem on bipartite circle graphs does not admit a fully polynomial-time approximation scheme (FPTAS).
\end{corollary}
\begin{proof}
Suppose that an FPTAS exists. Let $N\ge1$ be the number of vertices of the input graph, and let $\OPT$ denote the size of a minimum dominating set. Set $\eps=1/(2N)$. The scheme returns a dominating set $D$ in time polynomial in $N$ and $1/\eps=2N$, such that
\[
\OPT\le |D|\le(1+\eps)\OPT\le\OPT+\tfrac12,
\]
where the last inequality follows from $\OPT\le N$. Since $|D|$ and $\OPT$ are integers, $|D|=\OPT$. Thus, the MDS problem on bipartite circle graphs can be solved exactly in polynomial time, contradicting Theorem~\ref{thm:hardness} unless $\mathrm{P}=\mathrm{NP}$.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Approximation Algorithm} \label{sec:approxAlg}
Let $\I=\I_R \cup \I_B$ be a set of intervals arranged along a horizontal line $L$ and corresponding to a bipartite circle graph $G$, such that $\I_R$ is a set of $n$ red intervals and $\I_B$ is a set of $m$ blue intervals.
Let $D^*$ be a minimum dominating set of $G$, and let $|D^*|$ denote its size.
Every isolated vertex of $G$, i.e., every interval of $\I$ that does not intersect any interval of the other color, belongs to every dominating set of $G$. Therefore, we remove all such intervals in advance and add them to the computed solution at the end; this does not affect the approximation ratio. Hence, from now on, we assume that each interval of $\I$ intersects at least one interval of the other color.
In this section, we present a polynomial-time approximation algorithm that computes a dominating set $D$ of $G$, such that $|D| \le 2\cdot|D^*|$.
The idea of the algorithm is to compute a minimum dominating set $R$ that dominates all the blue intervals of $\I_B$ and a minimum dominating set $B$ that dominates all the red intervals of $\I_R$, and to take $D = R \cup B$. In the following, we show how to compute the set $R$. Computing the set $B$ is symmetric.

\subsection{Computing the Set \texorpdfstring{$R$}{R}} \label{sec:R}
In this section, we present a dynamic programming algorithm that computes a minimum set $R$ of red intervals that dominate all blue intervals in $\I_B$.
Such a set exists, since each blue interval intersects at least one red interval.

Let $N=n+m$, and let $\P=\{p_1, p_2, \dots, p_{2N}\}$ be the set of endpoints of the $N$ intervals in $\I$ listed from left to right.
We assume, without loss of generality, that the points in $\P$ are distinct and located on consecutive integers $1,2,\dots,2N$.
For an interval $I \in \I$, let $s(I)$ and $e(I)$ denote the starting and ending points (i.e., the left and right endpoints) of $I$, respectively, and let $C(I)$ denote the set of intervals in $\I$ that intersect $I$, i.e., $C(I) = \{I' \in \I:s(I') < s(I) < e(I') < e(I) \text{ or } s(I) < s(I') < e(I) < e(I')\}$.

For each $1 \le i \le j \le 2N$, let $\P[i,j]=\{p_i,p_{i+1},\dots,p_j\}$ be the subset of $\P$ containing the points between $p_i$ and $p_j$.
Let $\I_B[i,j]$ denote the set of blue intervals in $\I_B$ that have both endpoints in $\P[i,j]$, i.e., $\I_B[i,j] = \{b \in \I_B:i \le s(b) < e(b) \le j\}$.
Let $\I^+_R[i,j]$ denote the set of red intervals in $\I_R$ whose ending points are in $\P[i,j]$, i.e., $\I^+_R[i,j] = \{r \in \I_R:i \le e(r) \le j\}$.

\paragraph{Subproblems.}
For each $1 \le i \le j \le 2N$, a subproblem is defined on the points in $\P[i,j]$.
More precisely, a subproblem is to compute the minimum number of red intervals from $\I^+_R[i,j]$ that dominate the blue intervals in $\I_B[i,j]$.
For each subproblem $\P[i,j]$, we define $M[i,j]$ to be the minimum number of red intervals from $\I^+_R[i,j]$ that dominate the blue intervals in $\I_B[i,j]$.
If $\I_B[i,j] = \emptyset$ (in particular, if $i=j$), then we set $M[i,j] = 0$. If no such set of red intervals exists, then we set $M[i,j]=\infty$. Moreover, we use the convention that $M[i,j]=0$ if $i>j$.

Let $b=LB[i,j]$ be the blue interval in $\I_B[i,j]$ having the leftmost starting point $s(b)$.
For each $r \in C(b)$ such that $e(r) \le j$, we define a value $f(r)$ as follows:

\begin{itemize}
    \item \textbf{If} $s(b) < s(r) < e(b)$, \textbf{then}
                \[
                    \begin{aligned}
                    f(r) = M[s(b)+1, s(r)-1] + M[s(r)+1,e(r)-1] + M[e(r)+1,j] + 1.
                    \end{aligned}
                \]

    \item \textbf{If} $s(b) < e(r) < e(b)$, \textbf{then}
    \[
        \begin{aligned}
            f(r) = M[s(b)+1, e(r)-1] +
                     M[e(r)+1,j] + 1.
        \end{aligned}
    \]
\end{itemize}

The following lemma establishes the optimal substructure property of $M[i,j]$.
\begin{lemma} \label{lemma:DP}
For each subproblem $\P[i,j]$, $M[i,j]$ satisfies the following recurrence, where the minimum over the empty set is $\infty$:
\[
M[i,j] =
\begin{cases}
\quad 0  &:\text{if } i \ge j \text{ or }  \I_B[i,j] = \emptyset; \\
\underset{\underset{ e(r) \le j}{r \in C(LB[i,j])}}{\min} f(r)  &:\text{otherwise.}
\end{cases}
\]
\end{lemma}
\begin{proof}
If $i\ge j$ or $\I_B[i,j]=\emptyset$, then there are no blue intervals to dominate, and hence $M[i,j]=0$. Assume, therefore, that $\I_B[i,j]\neq\emptyset$, and let $b=LB[i,j]$.

We prove the recurrence by showing both inequalities. First, if $M[i,j]=\infty$, then the inequality $\min f(r)\le M[i,j]$ is trivial. Otherwise, let $\widehat R$ be an optimal solution for the subproblem $\P[i,j]$, so $|\widehat R|=M[i,j]$. Since $b$ must be dominated, $\widehat R\cap C(b)\neq\emptyset$. Let $r$ be the interval of $\widehat R\cap C(b)$ with the leftmost starting point. Since $\widehat R\subseteq\I_R^+[i,j]$, we have $e(r)\le j$. We distinguish between two cases.

\medskip
\noindent
{\bf Case~1:} $\boldsymbol{s(b) < s(r) < e(b)}$. Since $r\in C(b)$, this implies $e(b)<e(r)$. Thus, every blue interval of $\I_B[i,j]\setminus C(r)$ belongs to exactly one of $\I_B[s(b)+1,s(r)-1]$, $\I_B[s(r)+1,e(r)-1]$, or $\I_B[e(r)+1,j]$; see Figure~\ref{fig:DP-three}. Indeed, no other blue target can contain $r$: such a target would start after $s(b)$ and before $s(r)$, and end after $e(r)>e(b)$, properly overlapping $b$. Any blue target that straddles either cut point without containing $r$ properly overlaps $r$. We now show that red dominators in $\widehat R\setminus\{r\}$ of targets in each of the three ranges have their ending points in the corresponding range. For a target $x$ in the first range, a red dominator $q$ must end after $s(x)>s(b)$. If $e(q)>s(r)$, then $q$ must contain $r$, since it starts before $s(r)$ and cannot cross $r$. If $s(q)<s(b)$, it contains $x$ and does not dominate it; otherwise $s(b)<s(q)<s(r)<e(b)<e(q)$, so $q$ crosses $b$ and starts before $r$, contradicting the choice of $r$. Thus $e(q)<s(r)$. For a target in the middle range, any red dominator must be contained in $r$, since containing or disjoint red intervals cannot cross a target contained in $r$. Finally, a red dominator of a target in the last range ends after the start of that target and at most at $j$. The ending-point ranges are disjoint. Consequently,
\[
\begin{aligned}
M[s(b)+1,s(r)-1] &+ M[s(r)+1,e(r)-1] +M[e(r)+1,j]+1 \le |\widehat R|=M[i,j].
\end{aligned}
\]
The left-hand side is $f(r)$, and thus $f(r)\le M[i,j]$.

\begin{figure}[htb]
    \centering
    \includegraphics[width=0.8\textwidth]{DP11.pdf}
    \caption{Case~1: $s(b) < s(r) < e(b)$. Here, $r$ partitions the subproblem $\P[i,j]$ into three independent subproblems: $\P[s(b)+1, s(r)-1]$, $\P[s(r)+1,e(r)-1]$, and $\P[e(r)+1,j]$.}
    \label{fig:DP-three}
\end{figure}

\medskip
\noindent
{\bf Case~2:} $\boldsymbol{s(b) < e(r) < e(b)}$. In this case, every blue interval of $\I_B[i,j]\setminus C(r)$ belongs to exactly one of $\I_B[s(b)+1,e(r)-1]$ or $\I_B[e(r)+1,j]$; see Figure~\ref{fig:DP-two}. No blue target can contain $r$, since its start is at least $s(b)>s(r)$. A target in the first range is contained in $r$, so any red dominator must be contained in $r$ and end after the start of the target, hence in the first range. A red dominator of a target in the second range must end after the start of the target and at most at $j$. Hence,
\[
M[s(b)+1,e(r)-1]+M[e(r)+1,j]+1=f(r)\le M[i,j].
\]

\begin{figure}[htb]
    \centering
    \includegraphics[width=0.78\textwidth]{DP21.pdf}
    \caption{Case~2: $s(b) < e(r) < e(b)$. Here, $r$ partitions the subproblem $\P[i,j]$ into two independent subproblems: $\P[s(b)+1, e(r)-1]$ and $\P[e(r)+1,j]$.}
    \label{fig:DP-two}
\end{figure}
Thus,
\[
\min_{\substack{r\in C(b)\\ e(r)\le j}} f(r)\le M[i,j].
\]

For the reverse inequality, fix any $r\in C(b)$ with $e(r)\le j$ and $f(r)<\infty$. Take optimal solutions for the subproblems occurring in the definition of $f(r)$ and add $r$. The same partition argument above shows that $r$ dominates all blue intervals in $C(r)$, while the chosen subproblem solutions dominate every blue interval of $\I_B[i,j]\setminus C(r)$. Their union is therefore a feasible solution for $\P[i,j]$ of size at most $f(r)$. Hence $M[i,j]\le f(r)$ for every admissible $r$, and therefore
\[
M[i,j]\le \min_{\substack{r\in C(b)\\ e(r)\le j}} f(r).
\]
Combining the two inequalities proves the recurrence.
\end{proof}

According to Lemma~\ref{lemma:DP}, our goal is to compute $M[1,2N] = |R|$.

\subsubsection{Algorithm Implementation and Running Time}
We focus on computing $M[1,2N] = |R|$. By slightly modifying the algorithm using a standard backtracking technique, an actual minimum dominating set $R$ can also be recovered within asymptotically the same time complexity.

We compute $M[1, 2N]$ using dynamic programming.
The dynamic programming table $M$ has an entry $M[i,j]$ for each $1\le i\le 2N+1$ and $0\le j\le 2N$. All entries with $i>j$ are initialized to $0$. For $i\le j$, the entry $M[i,j]$ stores the solution for the subproblem defined on $\P[i,j]$, i.e., the minimum number of red intervals from $\I^+_R[i,j]$ needed to dominate all blue intervals in $\I_B [i,j]$.

We fill in the table iteratively in such a way that, for each entry $M[i,j]$, all of the entries needed to compute $M[i,j]$ have already been computed. To this end, we fill the table $M$ in increasing order of the length $j-i$. For each $1 \le i \le j \le 2N$, in increasing order of $j-i$, if $i=j$ or $\I_B[i,j] = \emptyset$, then we set $M[i,j] = 0$. Otherwise, for $b = LB[i,j]$ and for each $r \in C(b)$ with $e(r) \le j$, we compute $M[s(b)+1, s(r)-1] + M[s(r)+1,e(r)-1] + M[e(r)+1,j] + 1$, in case $s(b) < s(r) < e(b) < e(r)$, or $M[s(b)+1, e(r)-1] + M[e(r)+1,j] + 1$, in case $s(r) < s(b) < e(r) < e(b)$, and take the minimum over these values; see Algorithm~\ref{algo:alg1}.
\begin{algorithm}[ht]
\caption{\textsc{ComputeM}$(\I_R,\I_B)$}
\label{algo:alg1}
\begin{algorithmic}[1]
\REQUIRE A set $\I_R$ of $n$ red intervals and a set $\I_B$ of $m$ blue intervals, each intersecting at least one red interval.
\ENSURE The minimum number of red intervals from $\I_R$ needed to dominate all intervals in $\I_B$.

\STATE $N \leftarrow n + m$.
\STATE let $1,2,\ldots,2N$ be the endpoints of $\I_R \cup \I_B$ listed from left to right.
\FOR {$i \leftarrow 1$ to $2N+1$}
	\FOR {$j \leftarrow 0$ to $2N$}
        \STATE \textbf{if} $i>j$ \textbf{then} $M[i,j] \leftarrow 0$ \textbf{else} $M[i,j] \leftarrow \infty$
    \ENDFOR
\ENDFOR

\FOR {each $b \in \I_B$}
	\STATE let $C(b)$ be the set of red intervals intersecting $b$.
\ENDFOR

\FOR{$\ell=0$ to $2N-1$}
    \FOR{$i=1$ to $2N-\ell$}
        \STATE $j\leftarrow i+\ell$
        \IF{$i=j$ or $\I_B[i,j]=\emptyset$}
            \STATE $M[i,j]\leftarrow 0$
        \ELSE
            \STATE let $b=LB[i,j]$ be the interval in $\I_B[i,j]$ with leftmost endpoint $s(b)$.
            \FOR{each $r\in C(b)$ with $e(r)\le j$}
                \IF{$s(b)<s(r)<e(b)<e(r)$}
                    \STATE $M[i,j]\leftarrow \min\bigl\{M[i,j] \ , \ M[s(b)+1,s(r)-1]$ $+ M[s(r)+1,e(r)-1]$ $+M[e(r)+1,j]+1\bigr\}$
                \ELSIF{$s(r)<s(b)<e(r)<e(b)$}
                    \STATE $M[i,j]\leftarrow \min\bigl\{M[i,j] \ , \ M[s(b)+1,e(r)-1]$ $+M[e(r)+1,j]+1\bigr\}$
                \ENDIF
            \ENDFOR
        \ENDIF
    \ENDFOR
\ENDFOR

\STATE \RETURN $M[1,2N]$
\end{algorithmic}
\end{algorithm}

\paragraph{Running Time.}
For each interval $b \in \I_B$, we can compute $C(b)$ in $O(n)$ time.
Moreover, we can compute $LB[i,j]$ for all $i\le j$ in $O(N^2)$ total time: if $i$ is the starting point of a blue interval $b$ with $e(b)\le j$, then $LB[i,j]=b$; otherwise, $LB[i,j]=LB[i+1,j]$, where $LB[i,j]$ is undefined if $i\ge j$. Notice that $\I_B[i,j]=\emptyset$ if and only if $LB[i,j]$ is undefined.
For each entry $M[i,j]$, we consider every red interval that intersects $LB[i,j]$. Thus, $M[i,j]$ can be computed in $O(n)$ time. Since the table $M$ has $O(N^2)$ entries, the total running time for computing $|R| = M[1,2N]$ is $O(N^2 n) = O((n+m)^2n)$.

\paragraph{Recovering $R$.}
To recover the actual set $R$, we store, for each entry $M[i,j]$, a red interval $r$ that attains the minimum. After the table has been filled, we backtrack from $M[1,2N]$ and recursively collect the selected red intervals.

\subsection{Approximating the MDS Problem}
Recall that $D^*$ denotes a minimum dominating set of $G$.
We compute a minimum dominating set $R$ of red intervals that dominate the blue intervals in $\I_B$, using the algorithm described in Section~\ref{sec:R}.
Using a symmetric algorithm, we compute a minimum set $B$ of blue intervals that dominates all red intervals in $\I_R$.
\begin{lemma} \label{lemma:approx}
$|R|\le |D^*|$ and $|B|\le |D^*|$.
\end{lemma}
\begin{proof}
Consider a minimum dominating set $D^*$. Every blue interval in $\I_B$ is either in $D^*$ or is dominated by some red interval in $D^*$. Since every blue interval is intersected by at least one red interval, we can replace each blue interval in $D^*$ with an arbitrary intersecting red interval from $\I_R$. This yields a set $R'$ of red intervals of size at most $|D^*|$ that dominates all the blue intervals. Since $R$ is a minimum dominating set of the blue intervals, we have $|R| \le |R'| \le |D^*|$.
A symmetric argument holds for $B$.
\end{proof}

Let $D = R \cup B$. By Lemma~\ref{lemma:approx}, $|D| \le 2\cdot |D^*|$.

\begin{theorem} \label{thm:approx}
Given a bipartite circle graph $G$ represented by $N=n+m$ chords, one can compute a dominating set of size at most $2\OPT$ in $O(N^3)$ time, or in $O((\OPT+1)N^2)$ time using the budget-sensitive implementation of Section~\ref{sec:budget}.
\end{theorem}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{A budget-sensitive implementation}\label{sec:budget}
For the parameterized algorithm, we only need to determine whether a one-sided dominating set has a size at most a given budget $K$, and recover an optimum if it does. We now show how to compute the truncated table
\[
 M_K[i,j]=\min\{M[i,j],K+1\}
\]
in $O((K+1)N^2)$ time. The value $K+1$ represents either infeasibility or a solution exceeding the budget. All arithmetic is truncated at $K+1$. This is valid since the recurrence in Lemma~\ref{lemma:DP} uses only nonnegative additions and minima.

\begin{lemma}\label{lem:budget-monotone}
For a fixed right boundary $j$, $M_K[i,j]$ is nonincreasing as $i$ increases.
\end{lemma}
\begin{proof}
When $i$ increases to $i'$, the blue targets form a subset of the old targets. A red interval whose ending point is less than $i'$ cannot intersect any of the remaining blue targets. Removing such red intervals from an old feasible solution, therefore, preserves feasibility. The same inequality holds after truncation.
\end{proof}

The blue intervals form a laminar forest: the parent of a blue interval is its smallest proper blue container, if one exists. Assign each blue interval its depth in this forest, starting with depth one. For a red interval $r$, the blue intervals that properly overlap $r$ fall into two chains,
\[
 s(b)<s(r)<e(b)<e(r),\qquad s(r)<s(b)<e(r)<e(b);
\]
see Figure~\ref{fig:budget}(a). In each chain, increasing starting points follow a consecutive downward path in the forest: the blue intervals all contain the same endpoint of $r$, and any blue container between two such intervals also properly overlaps $r$. For each $b$ on either chain, define
\[
 c_r(b)=\begin{cases}
 1+M_K[s(b)+1,s(r)-1]+M_K[s(r)+1,e(r)-1],&s(b)<s(r),\\
 1+M_K[s(b)+1,e(r)-1],&s(r)<s(b),
 \end{cases}
\]
with truncation at $K+1$. By Lemma~\ref{lem:budget-monotone}, the values on each chain are nonincreasing, so the finite values at most $K$ comprise at most $K$ maximal constant-cost subpaths per chain. For a fixed column $j\ge e(r)$, the candidate $r$ in the recurrence for a blue interval $b$ has cost
\[
 c_r(b)+M_K[e(r)+1,j].
\]
Thus, each stored subpath with a constant cost contributes one common value to every blue interval on that subpath.
Figure~\ref{fig:budget}(b) illustrates the partition of a chain into constant-cost subpaths and the upward propagation of their witnesses.

\begin{figure}[htb]
    \centering
    \includegraphics[width=0.78\textwidth]{budget.pdf}
    \caption{Illustrating the budget-sensitive implementation. (a) The blue intervals intersecting a red interval $r$ form two crossing chains in the blue laminar forest.
    (b) An illustrative partition of a crossing chain into two maximal constant-cost subpaths. Each witness is inserted at the bottom vertex of its subpath and propagated upward to its top vertex. The cost values in (b) are illustrative; other intervals of the instance are omitted from (a).}
    \label{fig:budget}
\end{figure}

\paragraph{Implementation.}
Process columns $j$ in increasing order, and within a column, process $i=j,j-1,\ldots,1$. If $i$ is not the start of a blue interval with an end at most $j$, then $M_K[i,j]=M_K[i+1,j]$: the target family is unchanged, and a red interval ending at $i$ cannot dominate any target with a start greater than $i$. Otherwise, $b$ starting at $i$ is the leftmost target. Use the following data structure to obtain the minimum candidate cost for $b$.

For each blue interval $b$ and each cost $v\in\{0,\ldots,K\}$, maintain an entry containing a red witness and the minimum top depth of any active constant-cost subpath of value $v$ reaching $b$. At the beginning of each column, all buckets are initialized to be empty. When reaching $i=e(r)$, activate the at most $2K$ stored subpaths of $r$. For a subpath from ancestor $a$ to descendant $z$ of internal cost $c$, compute $v=c+M_K[e(r)+1,j]$; if $v\le K$, insert the witness $r$ and the depth of $a$ at $z$ in bucket $v$, retaining only the smallest top depth. Both chains consist of intervals starting strictly before $e(r)$, so activation precedes all their queries. At a blue start $i=s(b)$, the smallest nonempty bucket whose top depth is at most the depth of $b$ is the required minimum (or $K+1$ if none exists). After processing this start, propagate each entry to the parent of $b$ only if its top depth is at most the parent's depth, again retaining the smallest depth per bucket. Propagate even when $e(b)>j$, since the path information may still be needed at ancestors. The descending scan visits descendants before ancestors. An entry covers precisely the path up to its top depth; when two entries reach the same node at the same cost, the one extending farther toward the root subsumes the other. Induction over the scan, therefore, proves that each query sees exactly the minimum admissible cost in the recurrence. Store its red witness for reconstruction.

\begin{theorem}\label{thm:budget}
Given the two color classes of $N$ intervals and a budget $K\ge0$, one-sided domination can be solved up to budget $K$ in $O((K+1)N^2)$ time and $O(N^2)$ space (with $K$ capped at the number of candidate red intervals).
\end{theorem}
\begin{proof}
Precompute the laminar forest and the two ordered crossing chains for every red interval in $O(N^2)$ time. Compute the constant-cost subpaths of $r$ once, when column $e(r)$ is first reached: all internal table entries have earlier columns. This takes $O(N^2)$ total time over all red intervals. In any column, each red interval activates at most $2K$ subpaths, and each blue interval requires $O(K+1)$ time to query and propagate; initialization also costs $O((K+1)N)$. Thus, the running time is $O((K+1)N^2)$. The table and stored witnesses take $O(N^2)$ space, and the forest, chains, subpaths, and current-column buckets take at most $O(N^2+KN)$ space. The stored minimizing red witnesses permit the same backtracking as the original recurrence.
\end{proof}

\paragraph{An optimum-sensitive approximation bound.}
Theorem~\ref{thm:budget} also improves the running time of the $2$-approximation. After removing isolated vertices, compute $R$ and $B$ by testing budgets $0,1,2,4,\ldots$ (capped at the respective number of candidates) until each optimum is recovered. By Lemma~\ref{lemma:approx}, both optima are at most $\OPT$, the minimum dominating-set size of the original graph. The sum of the tested budgets plus one per test is $O(\OPT+1)$, so the $2$-approximation, including the isolated vertices, takes $O((\OPT+1)N^2)$ time. This is at most cubic since $\OPT\le N$.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{PTAS for the MDS Problem} \label{sec:PTAS}
Let $G$ be a bipartite circle graph represented by a set $\I=\I_R \cup \I_B$ of intervals arranged along a horizontal line $L$, such that $\I_R$ is a set of $n$ red intervals, and $\I_B$ is a set of $m$ blue intervals.
In this section, we show that the standard local search algorithm leads to a PTAS for computing a minimum dominating set of $G$. For the analysis, we use a separator-based technique introduced independently by Chan and Har-Peled~\cite{Chan2012} and by Mustafa and Ray~\cite{Mustafa2010}. The key step in this proof technique is to show the existence of a planar graph satisfying a locality condition (to be defined in Section~\ref{sec:PTASratio}).

The algorithm is given in Section~\ref{sec:PTASalg}, and the analysis of the approximation ratio is provided in Section~\ref{sec:PTASratio}.

\subsection{The Algorithm} \label{sec:PTASalg}
A dominating set $D \subseteq \I$ is called $\ell$-\textit{locally optimal} if one cannot obtain a smaller dominating set by replacing a subset $X \subseteq D$ of size at most $\ell$ with a subset of size at most $|X|-1$ from $\I$. Given a constant $0<\eps\le 1$, our algorithm computes an $\ell$-locally optimal dominating set for $\ell=\lceil\frac{c}{\eps^2}\rceil$, where $c$ is a suitably large constant.
The algorithm begins with an arbitrary dominating set $D$ of $G$ (for example, the dominating set computed in Section~\ref{sec:approxAlg}) and proceeds by making small exchanges of size at most $\ell$. That is, as long as there is a subset $X \subseteq D$ of size $|X| \le  \ell$ and a subset $X' \subseteq \I$ of size $|X'| < |X|$ such that $(D\setminus X) \cup X'$ is a dominating set of $G$, we replace $D$ with $(D\setminus X) \cup X'$. The algorithm stops when no further improvements exist and returns $D$.

Since the size of $D$ decreases by at least one after each iteration, the number of iterations is at most $n+m$. For fixed $\ell$, an improving exchange can be found by enumerating all pairs $(X,X')$ with $|X|\le \ell$ and $|X'|<|X|$, and testing whether $(D\setminus X)\cup X'$ is a dominating set. This takes $(n+m)^{O(\ell)}$ time per iteration. Hence, the total running time is $(n+m)^{O(\ell)}=(n+m)^{O(1/\eps^2)}$. Notice that the algorithm uses only the graph $G$; the interval model is used only in the analysis.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Approximation Ratio} \label{sec:PTASratio}
We now analyze the approximation ratio of our algorithm based on the framework of~\cite{Chan2012,Mustafa2010}.
Let $D$ denote the locally optimal dominating set obtained by the algorithm, and let $O$ denote an optimal dominating set of $G$. We may assume that $D\cap O=\emptyset$ after the following standard reduction. Let $Q=D\cap O$, and let
\[
\I_0=\{x\in\I : x\text{ is not dominated by any interval of }Q\}
\]
be the family of intervals that still need to be dominated. The available dominators in the residual problem are the intervals of $\I\setminus Q$. Let $D'=D\setminus Q$ and $O'=O\setminus Q$. Hence, both $D'$ and $O'$ dominate every interval of $\I_0$. Moreover, $D'$ is $\ell$-locally optimal for this residual problem, since any improving exchange for $D'$ using intervals of $\I\setminus Q$ would also yield an improving exchange for $D$ after adding the fixed set $Q$. Thus, it is sufficient to compare $D'$ and $O'$ on the target family $\I_0$. At the end, a bound $|D'|\le(1+\eps)|O'|$ implies
\[
|D|=|Q|+|D'|\le |Q|+(1+\eps)|O'|\le(1+\eps)|O|.
\]
For notational simplicity, we henceforth write $D$ and $O$ for $D'$ and $O'$, respectively. The ambient interval family remains $\I$, while $\I_0$ denotes the residual target family; in particular, $D\cap O=\emptyset$.

\begin{lemma}[Locality Condition]\label{lemma:LocalityCondition}
There exists a planar graph $H = (D \cup O,E_H)$, such that for every interval $x \in \I_0$, there is an interval $u \in D$ dominating $x$ and an interval $v \in O$ dominating $x$, such that $(u,v) \in E_H$.
\end{lemma}

Section~\ref{sec:LocalityCondition} gives a direct geometric proof of Lemma~\ref{lemma:LocalityCondition}. Once we establish the locality condition, the analysis of the algorithm is the same as in~\cite{Mustafa2010}; for completeness, we include the proof, specialized to our setting.

Since the graph $H = (D \cup O,E_H)$ is planar, the following planar separator theorem can be used.
\begin{theorem}[Frederickson~\cite{Federickson1987}] \label{thm:Frederickson}
There are constants $c_0,c_1,c_2,c_3\ge 1$, such that for any planar graph $G=(V,E)$ with $|V|$ vertices and a parameter $1 \le r \le |V|$, there exists a set $S \subseteq V$ of size at most $\frac{c_1|V|}{\sqrt{r}}$ and a partition of $V\setminus S$ into $t\le \frac{c_0|V|}{r}$ sets $V_1,V_2,\dots,V_t$ satisfying:
\begin{enumerate}
    \item $|V_i| \le c_2r$, for every $1 \le i \le t$,
    \item $N(V_i) \cap V_j = \emptyset$, for every $i \neq j$, and
    \item $|N(V_i) \cap S| \le c_3\sqrt{r}$, for every $1 \le i \le t$,
\end{enumerate}
where $N(V')=\{u \in V\setminus V' : \exists v \in V' \text{ such that } (u,v) \in E\}$.
\end{theorem}

If $|D|\le \ell$, then $|D|\le |O|$, since otherwise replacing $D$ with $O$ would be an improving exchange, and we are done. Hence, we assume that $|D|>\ell$. Let $r=\frac{\ell}{c_2}$. Thus, $r\le \ell<|D|\le |D|+|O|$, and, by the choice of the constant $c$ below, $r\ge 1$.
We apply Theorem~\ref{thm:Frederickson} to the graph $H = (D \cup O,E_H)$ of Lemma~\ref{lemma:LocalityCondition}, setting $|V| = |D| + |O|$ and $r=\frac{\ell}{c_2}$, where $c_2$ is the constant in Theorem~\ref{thm:Frederickson}.
Hence, $|V_i| \le \ell$, for every $1 \le i \le t$.

Let $D_i = V_i \cap D$ and $O_i = V_i \cap O$. We claim that
\[
|D_i| \le |O_i| + |N(V_i) \cap S|.
\]
Otherwise, replace $D_i$ with $O_i\cup(N(V_i)\cap S)$. This replacement preserves feasibility for the residual problem. Indeed, suppose that an interval $x\in\I_0$ would become undominated after deleting $D_i$. Then every $D$-interval dominating $x$ belongs to $D_i$. By the locality condition, there are intervals $u\in D$ and $v\in O$ that both dominate $x$ and satisfy $(u,v)\in E_H$. Since every $D$-dominator of $x$ lies in $D_i$, we have $u\in V_i$. Property~(2) of Theorem~\ref{thm:Frederickson} implies that a neighbor of $u$ outside $V_i$ must lie in $S$. Therefore, $v\in O_i$ or $v\in N(V_i)\cap S$, and in either case $v$ is present after the replacement and dominates $x$. Thus, the replacement is feasible for the residual problem. If $|D_i|>|O_i|+|N(V_i)\cap S|$, it is a strictly smaller dominating set obtained by an exchange of at most $|D_i|\le |V_i|\le \ell$ elements, contradicting the $\ell$-local optimality of $D$.
Therefore, we have
\[
\begin{aligned}
|D| & \le |S| + \sum_{i=1}^{t}|D_i| \  \le |S| +  \sum_{i=1}^{t}|O_i| + \sum_{i=1}^{t} |N(V_i) \cap S|.
\end{aligned}
\]
Since $O_1,O_2,\dots,O_t$ are disjoint, we have
\[
\begin{aligned}
|D| \le |O| + |S| + \sum_{i=1}^{t} |N(V_i) \cap S|.
\end{aligned}
\]
Since $\sum\limits_{i=1}^{t}|N(V_i) \cap S| \le t\cdot c_3\sqrt{r} \le \frac{c_0c_3 |V|}{\sqrt{r}} = \frac{c_0c_3(|D|+|O|)}{\sqrt{r}}$, $|S| \le \frac{c_1|V|}{\sqrt{r}}= \frac{c_1(|D|+|O|)}{\sqrt{r}}$, and $r=\frac{\ell}{c_2}$, we have
\[
\begin{aligned}
|D| \le |O| + \frac{c_1(|D|+|O|)}{\sqrt{\ell}/\sqrt{c_2}} + \frac{c_0c_3(|D|+|O|)}{\sqrt{\ell}/\sqrt{c_2}}.
\end{aligned}
\]
By setting $c_4 = (c_1+c_0c_3)\sqrt{c_2}$, we have
\[
\begin{aligned}
|D| \le |O| + \frac{c_4(|D|+|O|)}{\sqrt{\ell}}.
\end{aligned}
\]
Thus, we have
\[
\begin{aligned}
|D| \le \frac{1+c_4/\sqrt{\ell}}{1-c_4/\sqrt{\ell}} |O|.
\end{aligned}
\]
By choosing $\ell = \lceil\frac{c}{\eps^2}\rceil$ with $c = 9c_4^2$, we have $\sqrt{\ell}\ge\frac{3c_4}{\eps}\ge\frac{(2+\eps)c_4}{\eps}$, since $\eps\le 1$. Hence, $\frac{c_4}{\sqrt{\ell}}\le\frac{\eps}{2+\eps}<1$, and therefore $|D| \le (1+\eps) |O|$. Since $c_4^2\ge c_2$, we also have $\ell\ge c_2$, as required above. Together with the reduction above, this yields a PTAS, as summarized in the following theorem.

\begin{theorem}
Given a bipartite circle graph $G$ on $n$ red and $m$ blue vertices, and $0<\eps\le 1$, there exists an algorithm that computes, in time $(n+m)^{O(1/\eps^2)}$, a dominating set of $G$ of size at most $(1 +\eps)\OPT$, where $\OPT$ is the size of a minimum dominating set of $G$.
\end{theorem}

\subsection{Establishing the Locality Condition} \label{sec:LocalityCondition}
We give a direct geometric proof of Lemma~\ref{lemma:LocalityCondition}. We use the chord representation of the bipartite circle graph, with distinct chord endpoints.

\begin{proof}[Proof of Lemma~\ref{lemma:LocalityCondition}]
Let $\Delta_1$ and $\Delta_2$ be two copies of the disk of the chord model. Identify their boundary circles pointwise, obtaining a sphere. In $\Delta_1$, draw the red chords of $D\cup O$ and the blue chords of $\I_0$; and in $\Delta_2$, draw the blue chords of $D\cup O$ and the red chords of $\I_0$. We call the copies of chords of $D\cup O$ \emph{candidate arcs} and the copies of chords of $\I_0$ \emph{target arcs}. If a chord belongs to both families, its two copies are drawn in different disks; see Figure~\ref{fig:ptas}.

The candidate arcs are pairwise disjoint. Within each disk they have the same color, and arcs in different disks cannot share a boundary endpoint because distinct chords have distinct endpoints. For the same reason, the target arcs are pairwise disjoint. A candidate arc meets a target arc if and only if the corresponding candidate dominates the corresponding target. Indeed, crossings between opposite-color chords are represented in the same disk, and self-domination is represented by the two common boundary endpoints of a chord and its target copy. There are no other intersections between the two families.

\begin{figure}[htb]
    \centering
    \includegraphics[width=0.82\textwidth]{ptas.pdf}
    \caption{The two-disk construction for red chords $u,v,r$ and blue chords $x,y,b$, with $D=\{u,x\}$, $O=\{v,y\}$, and $\I_0=\{u,v,r,x,y,b\}$. Thick dashed chords represent candidates in $D$, thick solid chords represent candidates in $O$, thin chords represent targets in $\I_0$, and thick green segments represent exchange subarcs. Equally numbered boundary points of the disks are identified. (a) $\Delta_1$ with red candidates and blue targets: the unselected chord $b$ contributes $(u,v)$, whereas $x$ and $y$ contribute $(v,x)$ and $(y,u)$ using self-domination. (b) $\Delta_2$ with blue candidates and red targets: the unselected chord $r$ contributes $(x,y)$, whereas $u$ and $v$ contribute $(u,y)$ and $(v,x)$ using self-domination. (c) The planar exchange graph after contracting candidate arcs and discarding parallel edges.}
    \label{fig:ptas}
\end{figure}

For each target chord $x\in\I_0$, traverse its target arc from one endpoint to the other and list its intersections with the candidate arcs in order, including intersections at the boundary endpoints. Label each intersection by $D$ or $O$ according to the candidate arc containing it. We distinguish between two cases. 
\medskip
\\ \textbf{Case 1:} $x\notin D\cup O$. All intersections with candidate arcs occur in the interior of the target arc of $x$. Since both $D$ and $O$ dominate $x$, there exist two consecutive intersections with different labels. Let $u\in D$ and $v\in O$ be the candidates containing these intersections. We draw the exchange edge $(u,v)$ along the subarc of the target arc of $x$ between them. 
\medskip
\\ \textbf{Case 2:} $x\in D\cup O$. Assume, without loss of generality, that $x\in D$. The two endpoints of its target arc belong to its candidate arc in the other disk and are therefore labeled by $D$. Since $O$ dominates $x$ and $D\cap O=\emptyset$, at least one interior intersection is labeled by $O$. If an intersection labeled by $O$ is consecutive to one of the boundary endpoints, let $v\in O$ be the corresponding candidate. We draw the exchange edge $(x,v)$ along the subarc of the target arc between that endpoint and the intersection with $v$. Otherwise, the first and last interior intersections are labeled by $D$, so there exist two consecutive interior intersections with different labels. In this case, we construct the exchange edge as in Case~1.

In both cases, the interior of the chosen subarc meets no candidate arc, and its endpoints lie on candidate arcs belonging to different solutions. The exchange subarcs contributed by distinct targets are disjoint because the target arcs are pairwise disjoint. Note that a candidate chord contributes an exchange edge only if it also belongs to $\I_0$.

Contract each candidate arc to a vertex. More formally, subdivide the union of the candidate arcs and the chosen exchange subarcs at their common endpoints and contract the edges of each candidate arc. This yields a graph embedded on the sphere; after discarding parallel edges, it is a planar graph $H=(D\cup O,E_H)$; see Figure~\ref{fig:ptas}(c). For each target $x\in\I_0$, the edge chosen along $x$ joins a $D$-dominator and an $O$-dominator of $x$. Hence, $H$ satisfies the locality condition.
\end{proof}

\paragraph{Remark.}
The same two-disk representation also gives an alternative derivation via the planar-support theorem of Raman and Ray~\cite{RamanRay2018,RamanRay2020}. After removing a point from the sphere outside the arcs, take sufficiently small closed neighborhoods of the arcs in the plane, preserving all candidate--target intersections and disjointness within each family. The resulting families satisfy the hypotheses of their theorem. In the planar support of the candidates, the candidates meeting each target induce a connected subgraph, which necessarily contains an edge between $D$ and $O$.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{An efficient approximation scheme via first-order logic}\label{sec:eptas}
The exchange-graph argument also gives an EPTAS if the search for a bounded improving exchange can be implemented in fixed-parameter time in the exchange size. We use the first-order model-checking theorem of Hlin\v{e}n\'y and Pokr\'yvka~\cite{HlinenyPokryvka2022}, Theorem 4.1: a hereditary class of circle graphs omitting a fixed permutation graph has bounded twin-width, and its first-order model-checking problem is fixed-parameter tractable in the formula size. Bipartite circle graphs omit the permutation graph $K_3$. The positive direction of that theorem is unconditional: the proof constructs a bounded-twin-width interval-like representation matrix in polynomial time and performs model checking on it. We also need unary vertex marks. In the matrix representation, these are unary marks on the rows representing chords; a bounded-width contraction sequence can be refined by keeping each unary-label type separate in every part. For $p$ marks this splits each part into at most $2^p$ subparts, and a merge of two original parts is simulated by merging equal types, so the red degree increases by at most a function of $p$ and the original width. The first-order model-checking algorithm for augmented binary structures~\cite{TwinWidthI} therefore applies with a running time $g(|\phi|+p)N^{O(1)}$.

For a current dominating set $D$, mark its members with a unary predicate $D(x)$. To test whether an improving exchange removes exactly $q$ vertices and adds exactly $p<q$ vertices, existentially quantify distinct $x_1,\ldots,x_q$ in $D$ and distinct $y_1,\ldots,y_p$ outside $D$; require
\[
 \forall z\; \left[
 \exists w\left(D(w)\wedge\bigwedge_{i=1}^q w\ne x_i
       \wedge (w=z\vee E(w,z))\right)
 \;\vee\;
 \bigvee_{i=1}^p (y_i=z\vee E(y_i,z))\right].
\]
For $p=0$, the last disjunction is false. This formula has size depending only on the exchange limit $\ell$, where $q\le\ell$. It expresses exactly the feasibility of the exchange. Test all $0\le p<q\le\ell$. Recover witnesses using self-reduction: fix the existential variables one at a time, marking a proposed value with a unary singleton predicate and conjoining the corresponding constraint; try each vertex until a feasible extension is found. There are $O(\ell N)$ tests to recover a witness, using at most $2\ell+1$ unary marks. Hence, finding an improving exchange, or certifying its nonexistence, takes $g'(\ell)N^{O(1)}$ time.

The local-search analysis in Section~\ref{sec:PTASratio} applies without change with $\ell=\lceil c/\eps^2\rceil$. At most $N$ successful exchanges occur.
\begin{theorem}\label{thm:eptas}
For each $0<\eps\le1$, minimum dominating set on bipartite circle graphs admits a $(1+\eps)$-approximation computable in $f(1/\eps)N^{O(1)}$ time for a computable function $f$.
\end{theorem}
This argument does not provide a useful explicit dependence on $1/\eps$; a direct combinatorial EPTAS, for example, with dependence $2^{O(1/\eps^2)}$, remains a direction for further work.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{A single-exponential parameterized algorithm}\label{sec:FPT}
We now exploit the $2$-approximation and its budget-sensitive implementation to obtain an exact algorithm with single-exponential dependence on the size of the desired dominating set. The endpoints of the approximate solution partition the circle into $O(k)$ blocks. The non-crossing structure of each color class limits the number of nonempty bundles. Multiplicity guesses and covering certificates reduce the remaining search to systems of monotone inequalities, which we solve via 2-SAT.

\subsection{Preliminaries and the anchor}\label{sec:setting}
We consider a set of chords with distinct endpoints on an oriented circle. For chords $u,v$, write $u\sim v$ when their endpoints alternate cyclically. Each chord is adjacent to itself for purposes of domination, i.e., we use $N[u]=\{u\}\cup\{v:u\sim v\}$. There is a red/blue partition $\mathcal C_R\cup\mathcal C_B$ such that no pair in the same part crosses. A graph-only input can be converted to a chord representation using a standard circle-graph recognition/representation algorithm; recent linear-time recognition is due to Paul and Rutter~\cite{PaulRutter2026}. A bipartition of the represented graph yields the required coloring. The proof below uses only the supplied representation and this coloring.

Let $N$ denote the total number of chords and let $k$ denote the budget. Remove all isolated vertices, which are mandatory, and decrease the budget accordingly. If the remaining budget is negative, reject; if the remaining graph is empty, return the mandatory vertices. We may cap $k$ at the number of remaining chords.

By Lemma~\ref{lemma:approx}, if an MDS of size at most $k$ exists, then both optimum one-sided sets have a size of at most $k$. Use Theorem~\ref{thm:budget} with $K=k$ in both directions. If either optimum exceeds $k$, reject. Otherwise, their union $A$ is a $2$-approximate dominating set, computed in $O((k+1)N^2)$ time. If $|A|\le k$, return it together with the isolates. Henceforth $k<|A|\le2k$.

We partition the circle into blocks as follows; see Figure~\ref{fig:anchor}(b). Each endpoint of a chord in $A$ forms a singleton block. In addition, each nonempty open arc between two consecutive endpoints of $A$ forms a block. Let $h$ be the number of blocks; then $h\le4|A|=O(k)$. Notice that the endpoints of every chord belong to different blocks. Indeed, if both endpoints of a chord lie in the same open block, then this chord does not intersect any chord of $A$, contradicting the fact that $A$ is a dominating set. Moreover, each singleton block contains exactly one endpoint.

Let $K_1,K_2,\ldots,K_h$ be the blocks obtained by the partition in cyclic order, cutting immediately before a marked singleton endpoint. All comparisons within a block use the position on the circular arc obtained after this cut (not the initial numeric labels of the chord representation). A \emph{bundle} $S=(\chi,i,j)$ consists of all chords of color $\chi\in\{R,B\}$ with one endpoint in block $K_i$ and the other in block $K_j$, where $i<j$; see Figure~\ref{fig:anchor}(c). Order the chords of $S$ by the coordinate of their endpoint in $K_i$. Their endpoints in $K_j$ occur in reverse order; otherwise, two same-color chords would cross.

\begin{lemma}\label{lem:one-color}
For any two distinct blocks $K_i,K_j$, at most one of the bundles $(R,i,j)$ and $(B,i,j)$ is nonempty.
\end{lemma}
\begin{proof}
Suppose that $r\in(R,i,j)$ and $b\in(B,i,j)$. If one of the blocks is a singleton marked endpoint, then any chord incident to this block is the unique anchor chord having that endpoint. Thus $r$ and $b$ cannot both exist. We may therefore assume that both blocks are open gaps and, in particular, $r,b\notin A$.

Every endpoint of a chord $a\in A$ belongs to a singleton block. Consequently, the endpoints of $a$ lie outside the two open gaps containing the endpoints of $r$ and $b$. Whether $a$ crosses a chord joining these gaps depends only on which two gaps are joined and not on the positions of its endpoints inside the gaps. Hence, $a$ crosses $r$ if and only if it crosses $b$.

Since $A$ dominates $r$ and $r\notin A$, some $a\in A$ crosses $r$. Thus, $a$ also crosses $b$. Since $r$ and $b$ have different colors, this contradicts the fact that chords of the same color do not cross.
\end{proof}

Notice that Lemma~\ref{lem:one-color} relies on the fact that the blocks are defined by a dominating set. It may fail for an arbitrary partition of the circle into arcs such that no chord has both endpoints in the same arc.
\begin{figure}[htb]
\centering
\includegraphics[width=0.92\textwidth]{anchor.pdf}
\caption{(a) A bipartite circle graph with a minimum dominating set (thick chords) of size 4. (b) Anchor partition: The thick chords are the chords of the set $A$ of size 6 computed by the $2$-approximation. Each of their endpoints (large dots) forms a singleton block, and each nonempty open arc between two consecutive endpoints of $A$ (green arcs) forms a gap block; small dots represent unmarked endpoints within the gap blocks. The blocks are numbered $K_1,K_2,\ldots,K_{21}$ in cyclic order, starting at an endpoint of $A$. Empty gaps, such as the one between $K_3$ and $K_4$, are omitted. (c) The same chords drawn as intervals after cutting the circle immediately before $K_1$. Each bundle consists of same-color chords joining one fixed pair of blocks.}
\label{fig:anchor}
\end{figure}

\begin{lemma}\label{lem:bundles}
The number of nonempty bundles is at most $7|A|\le14k$. Moreover, for any $t$ gap blocks, at most $3t$ nonempty bundles join pairs of those blocks.
\end{lemma}
\begin{proof}
Consider any $t$ gap blocks in their cyclic order as vertices of a convex polygon. By Lemma~\ref{lem:one-color}, each pair supports at most one bundle. For a fixed color, two bundle edges with alternating distinct endpoints would give two crossing chords of that color. Consequently, the diagonals of that color are non-crossing. For $t\ge3$, there are at most $t-3$ diagonals of each color and at most $t$ polygon boundary edges in total across the two colors. Thus, there are at most $3t-6$ bundles, and the bound $3t$ also holds for $t<3$. There are at most $2|A|$ gap blocks. Singleton blocks contain only anchor endpoints, and each bundle incident to a singleton consists of the unique corresponding anchor chord. Therefore, there are at most $6|A|+|A|=7|A|$ nonempty bundles.
\end{proof}

\subsection{Domination traces on ordered bundles}\label{sec:traces}
For a target bundle $T=(\chi,i,j)$, number its chords $t_1,\ldots,t_{|T|}$ by increasing position in its first block $K_i$. Their endpoints in the second block $K_j$, therefore, decrease. Let $S$ be a source bundle. For a candidate $s_x\in S$, write
\[
 \tr_T(s_x)=\{a\in[|T|]: s_x=t_a\text{ or }s_x\text{ crosses }t_a\};
\]
see Figure~\ref{fig:trace}. Throughout, $[L,R]$ denotes the set of integers $\{a\in\mathbb Z:L\le a\le R\}$, which is empty if $L>R$. For a nonempty trace, we write $\tr_T(s_x)=[L_{S,T}(x),R_{S,T}(x)]$, where $L_{S,T}(x)=\min\tr_T(s_x)$ and $R_{S,T}(x)=\max\tr_T(s_x)$. For an empty prefix trace, we set $L_{S,T}(x)=1$ and $R_{S,T}(x)=0$; for an empty suffix trace, we set $L_{S,T}(x)=|T|+1$ and $R_{S,T}(x)=|T|$. An empty trace in the other cases is represented by $[1,0]$.

A bundle may contain $\Theta(N)$ chords. Thus, enumerating all possible choices of $k$ chords is not sufficient for an FPT algorithm. Instead, the chosen chords of one bundle are represented by increasing integer ranks. We show below that the interaction of a selected chord with another bundle can be described by monotone functions of its rank. This property will allow us to check each guess in polynomial time.
\begin{figure}[htb]
\centering
\includegraphics[width=0.6\textwidth]{trace.pdf}
\caption{A domination trace for two bundles sharing exactly one endpoint block. The blue target bundle $T=(B,i,j)=\{t_1,t_2,\dots,t_6\}$ consists of six pairwise non-crossing chords, ordered by their first endpoints in $K_i$. The red chord $s_x$ belongs to $S=(R,i,\ell)$, with $\ell\ne j$. It crosses $t_1,t_2,t_3,t_4$; thus $\tr_T(s_x)=\{1,2,3,4\}=[1,4]$. The same argument yields a suffix when the block order is reversed. Dashed blue curves correspond to the target chords outside the trace.}
\label{fig:trace}
\end{figure}

\begin{lemma}\label{lem:trace}
Let $S$ and $T$ be nonempty source and target bundles, respectively. For each $s_x\in S$, the trace $\tr_T(s_x)$ is a (possibly empty) interval of integer ranks. More precisely:
\begin{enumerate}[label=(\roman*)]
\item If $S$ and $T$ have the same color, the trace is $[x,x]$ when $S=T$, and empty otherwise.
\item If $S$ and $T$ have opposite colors and no common block, the trace is either empty or $[1,|T|]$, independently of $x$.
\item If $S$ and $T$ have opposite colors and exactly one common block, the trace is a prefix $[1,R_{S,T}(x)]$ or a suffix $[L_{S,T}(x),|T|]$, with its type determined by $S,T$. The cutoff is monotone in $x$.
\end{enumerate}
These are all the possibilities. In particular, a trace that is neither a prefix nor a suffix and is not an entire bundle can only be a singleton contributed by a selected chord of $T$ itself.
\end{lemma}
\begin{proof}
Property (i) follows since two chords of the same color do not cross. For (ii), the relative cyclic order of four distinct blocks fixes whether the two chords cross, independently of their positions within the blocks. For (iii), all endpoint comparisons are fixed except for the positions of the two endpoints in the common block. See Figure~\ref{fig:trace} for an example. Crossing is therefore determined by a single threshold in the order of the target endpoints. As those endpoints appear monotonically in target rank, the trace is a prefix or a suffix. The source endpoint also moves monotonically with its rank, so the cutoff is monotone.

By Lemma~\ref{lem:one-color}, opposite-color nonempty bundles cannot share both blocks. Thus, no further case can occur.
\end{proof}

\subsection{Multiplicity branching}\label{sec:branching}
Let $\calB$ denote the set of all nonempty bundles, and let $b=|\calB|$. By Lemma~\ref{lem:bundles}, $b=O(k)$.
We seek a dominating set $D$ of size at most $k$. We first guess its size $d=|D|$, where $0\le d\le k$. For each bundle $S\in\mathcal B$, we then guess the number $a_S$ of chords of $S$ that belong to $D$. Thus, the guessed multiplicities satisfy $0\le a_S\le |S|$ and $\sum\limits_{S\in\mathcal B}a_S=d$. 
%The number of such multiplicity vectors is at most $\binom{d+b-1}{b-1} \le 2^{d+b-1}=2^{O(k)}$. 
For each bundle $S$, we represent its $a_S$ selected chords by rank variables $X_{S,1}<\cdots<X_{S,a_S}$, where $X_{S,\ell}\in\{1,\ldots,|S|\}$ denotes the rank of the $\ell$-th selected chord of $S$.

\begin{lemma}\label{lem:block-order}
Fix an endpoint block $K$ and one of the two colors. In any choice of chords, their endpoints in $K$ have a uniquely determined relative order once their remote blocks and their ranks within the bundles are fixed.
\end{lemma}
\begin{proof}
Start the cyclic order immediately after $K$. For chords with distinct remote blocks $C,D$, let $C$ precede $D$ in this circular order. If their endpoints in $K$ were ordered in the same way as $C,D$, the four chord endpoints would alternate cyclically, contradicting the non-crossing of equal-color chords. Thus, endpoints in $K$ occur in the \emph{reverse} order of their remote blocks; see Figure~\ref{fig:merges}. Within a fixed bundle, the order at the first block is the order of the rank variables, and at the second block, it is its reverse, again by non-crossing. These rules determine a total order of all selected endpoints of that color in $K$.
\end{proof}
\begin{figure}[htb]
\centering
\includegraphics[width=0.58\textwidth]{merges.pdf}
\caption{Five selected chords incident to block $K$. The blue chords have their other endpoints in blocks $C$ and $D$, while the red chords have their other endpoints in block $F$. The monochromatic endpoint orders $b_1<b_2<b_3$ and $r_1<r_2$ are fixed by Lemma~\ref{lem:block-order}.}
\label{fig:merges}
\end{figure}

By Lemma~\ref{lem:block-order}, at each endpoint block, the relative order of the selected endpoints of one color is fixed by the remote-block order and the order of the rank variables. We do not guess how the red and blue orders interleave: the covering certificates in Section~\ref{sec:certificates} compare only selected chords of the color opposite to the target, so only the monochromatic orders are used. The only order constraints are the intra-bundle constraints $X_{S,\ell}+1\le X_{S,\ell+1}$, which also guarantee that the selected chords of one bundle are distinct; chords of distinct bundles are distinct since the bundles are disjoint.

\paragraph{Number of guesses.}
The total number of multiplicity vectors, summed over all $0\le d\le k$, is at most $\binom{k+b}{k}$ (equivalently, add a slack variable to make the sum exactly $k$). Since $b\le14k$, for $k\ge1$ this gives
\[
 \binom{k+b}{k}\le\binom{15k}{k}\le(15e)^k<2^{6k}.
\] This bound does not depend on the number of chords in a bundle. The bundle sizes affect only the domains of the rank variables.

\subsection{Covering certificates for target bundles}\label{sec:certificates}
Fix a multiplicity vector. Let $T$ be a target bundle, and let $a_T$ be its selected multiplicity. If $T$ is an anchor bundle, it consists of a single chord whose two endpoint blocks are singletons. This chord is dominated if it is selected, or if some selected opposite-color bundle crosses it. The latter condition is rank-independent because no other bundle meets its blocks. Thus anchor bundles can be checked and removed from the certificate enumeration; a failed check rejects the multiplicity vector. If a selected chord from an opposite-color bundle that shares no block with $T$ crosses every chord of $T$, then $T$ is already dominated. We need not consider it further.

By Lemma~\ref{lem:trace}, every other external dominator contributes an anchored prefix or suffix. The following lemma shows that only four of these dominators matter, and that they are determined by the multiplicity vector. Let $K$ be one of the two blocks of $T$, let $K'$ be the other one, and let $\alpha$ be the open arc from $K$ to $K'$ in the positive direction. We call a chord of an opposite-color bundle $S$ sharing only the block $K$ with $T$ an \emph{inner} chord at $K$ if the remote block of $S$ lies in $\alpha$, and an \emph{outer} chord at $K$ otherwise.

\begin{lemma}\label{lem:extremal}
Let $s$ be an inner (resp., outer) chord at $K$, and let $t\in T$. Then $s$ crosses $t$ if and only if the endpoint of $s$ in $K$ precedes (resp., follows) the endpoint of $t$ in $K$. Consequently, among the selected inner (resp., outer) chords at $K$, the one whose endpoint in $K$ is first (resp., last) dominates every chord of $T$ dominated by the others. This chord is $X_{S,1}$ or $X_{S,a_S}$ for a bundle $S$ determined by the multiplicity vector.
\end{lemma}
\begin{proof}
Traverse the circle in the positive direction, starting at the beginning of $K$. Both $s$ and $t$ have their first endpoint in $K$. If $s$ is inner, then the remote endpoint of $s$ is met before the endpoint of $t$ in $K'$. Thus, the endpoints alternate if and only if $s$ starts first. If $s$ is outer, then the remote endpoint of $s$ is met after the endpoint of $t$ in $K'$, and the endpoints alternate if and only if $t$ starts first. The second claim follows immediately. All inner and outer chords have the color opposite to $T$. By Lemma~\ref{lem:block-order}, their endpoints in $K$ are ordered in reverse order of their remote blocks and, within one bundle, by rank. Thus, the extreme selected chord belongs to the nonempty selected bundle with the extreme remote block, and it is the first or the last selected chord of that bundle.
\end{proof}

If $K$ is the first block of $T$, then the ranks of $T$ increase with the position in $K$, so the inner chords at $K$ contribute suffixes and the outer chords at $K$ contribute prefixes; see Figure~\ref{fig:certificate}. If $K$ is the second block of $T$, the roles are exchanged. Hence, by Lemma~\ref{lem:extremal}, there are at most two candidate prefixes and two candidate suffixes, each given by a specific rank variable. We guess one candidate prefix and one candidate suffix. This gives at most $2^2=4$ choices per target.

Let $P$ be the rightmost rank covered by the chosen prefix, with $P=0$ if no candidate prefix exists. Let $Q$ be the leftmost rank covered by the chosen suffix, with $Q=|T|+1$ if no candidate suffix exists. The functions $P$ and $Q$ are constants or monotone functions of their corresponding selected rank variables. By Lemma~\ref{lem:one-color}, there is no opposite-color bundle with the same block pair as $T$. Thus, the only remaining way to dominate a chord of $T$ is to select that very chord.

If $Q\le P+1$, the prefix and suffix already cover $T$. Otherwise, every rank in $[P+1,Q-1]$ must be selected from $T$; see Figure~\ref{fig:certificate}. Write the selected ranks of $T$ as
\[
  X_{T,1}<X_{T,2}<\cdots<X_{T,a_T}.
\]
We guess indices $1\le u\le v\le a_T$ and set
\begin{equation}\label{eq:gap}
 X_{T,u}=P+1,\qquad X_{T,v}=Q-1,\qquad
 X_{T,\ell+1}=X_{T,\ell}+1\quad(\text{for each }u\le\ell<v).
\end{equation}
If $Q\le P+1$, the certificate consists only of this inequality, and no rank variable of $T$ is involved.
\begin{figure}[htb]
\centering
\includegraphics[width=0.35\textwidth]{certificate.pdf}
\caption{A covering certificate for a blue target bundle \(T=\{t_1,t_2,\ldots,t_{10}\}\) at its first block $K$. The longest prefix and suffix dominated by selected outer and inner red chords $s_i$, $s_j$ are \([1,4]\) and \([8,10]\), respectively; the remote block of $s_i$ lies outside the arc from $K$ to the second block of $T$, and that of $s_j$ lies inside it. Here, \(P=4\) and \(Q=8\), and the uncovered interval is \([P+1,Q-1]=[5,7]\). Thus, the blue chords \(t_5\), \(t_6\), and \(t_7\) must be selected from \(T\) to complete the cover.}
\label{fig:certificate}
\end{figure}

\begin{lemma}[Completeness and soundness of the certificates]\label{lem:certificate}
Fix a multiplicity vector passing the anchor-bundle checks. The remaining target bundles are dominated if and only if each target either has a rank-independent full-trace dominator or admits one of the certificates above, satisfying $Q\le P+1$ or the constraints~\eqref{eq:gap}. The total number of combinations of certificates is $2^{O(k)}$.
\end{lemma}
\begin{proof}
\emph{Soundness.} If $Q\le P+1$, the selected anchored prefix and suffix together cover $[1,|T|]$. Otherwise, conditions~\eqref{eq:gap} imply that the selected chords represented by rank variables with indices $u,\ldots,v$ have exactly the consecutive ranks $P+1,\ldots,Q-1$. Each such chord dominates itself. Together with the prefix $[1,P]$ and suffix $[Q,|T|]$, they dominate every chord in $T$.

\emph{Completeness.} Consider a fixed selected set dominating $T$. If some selected chord has a full trace independent of its rank, we are done. Otherwise, retain the longest available anchored prefix and the longest available anchored suffix; choosing these cannot decrease the covered set. By Lemma~\ref{lem:extremal}, the longest ones are given by the candidates. If $Q\le P+1$, their union dominates $T$. If $Q>P+1$, each chord at ranks $P+1,\ldots,Q-1$ must itself be selected, by Lemmas~\ref{lem:one-color} and~\ref{lem:trace}. Since the selected ranks of $T$ are strictly increasing, these consecutive ranks are assigned to rank variables with consecutive indices $u,\ldots,v$. They satisfy~\eqref{eq:gap}, so the enumeration includes the required certificate.

\emph{Counting.} Given $a_T$ rank variables, there is one empty-gap certificate or at most $\binom{a_T+1}{2}$ choices of $(u,v)$. Each nonempty choice corresponds to a distinct consecutive nonempty subset of $\{1,\ldots,a_T\}$, and the empty-gap choice corresponds to the empty subset. Hence there are at most $2^{a_T}$ choices. Over all targets the gap choices therefore contribute at most $2^d$.

There is a nontrivial choice between the two possible prefixes (or suffixes) only if both endpoint blocks of the target contain selected endpoints: each end supplies at most one candidate prefix and one candidate suffix. Let $W$ be the set of gap blocks containing selected endpoints. The set $W$ is determined by the multiplicity vector and $|W|\le2d\le2k$. Every non-anchor target for which a nontrivial prefix or suffix choice occurs joins two blocks of $W$. By Lemma~\ref{lem:bundles} there are at most $3|W|\le6k$ such targets. They contribute at most $4^{6k}$ choices altogether. Thus the number of certificate combinations per multiplicity vector is bounded by $4^{6k}2^d\le2^{13k}$. This is single-exponential and does not depend on bundle sizes.
\end{proof}

\subsection{Feasibility by 2-SAT}\label{sec:sat}
Each rank variable $X$ has a domain $[M_X]$. For each $1\le p\le M_X+1$, introduce Boolean threshold atoms $P_{X,p}$ with the meaning $X\ge p$. Moreover, enforce $P_{X,1}$, $\neg P_{X,M_X+1}$, and $P_{X,p+1}\Rightarrow P_{X,p}$ for each $1\le p\le M_X$. Satisfying assignments encode precisely one integer rank $X\in[M_X]$.

Every rank-order or certificate condition is a conjunction of inequalities $f(X)\le g(Y)+a$ or $f(X)<g(Y)+a$, where $f,g$ are monotone rank functions and $a$ is a fixed integer. Since the functions have integer values, each strict inequality can be replaced by a non-strict inequality. Unary constraints and comparisons involving the same rank variable are included.

\begin{lemma}\label{lem:2sat}
For any fixed multiplicity and covering-certificate branch, a polynomial-size 2-CNF formula is satisfiable if and only if the branch admits distinct selected chords covering all target bundles.
\end{lemma}
\begin{proof}
First, impose the threshold-chain clauses. Consider one inequality $f(X)\le g(Y)+a$ with $X\ne Y$. For each violating pair $(p,q)$, i.e., $f(p)>g(q)+a$, create a clause excluding the quadrant on which both comparisons remain at least as unfavorable as at $(p,q)$. If $f$ is nondecreasing, the unfavorable condition on $X$ is $X\ge p$, and if nonincreasing, it is $X\le p$. If $g$ is nondecreasing, the unfavorable condition on $Y$ is $Y\le q$, and if nonincreasing, it is $Y\ge q$. Figure~\ref{fig:quadrants} illustrates the four cases. Each half-line is a threshold literal or its negation, so the negation of their conjunction is a 2-CNF clause. Monotonicity guarantees that the excluded quadrant consists entirely of violations and that any violating assignment belongs to the quadrant indexed by its own rank pair. Thus, the conjunction of these clauses is equivalent to the inequality. The argument also holds when the functions are not strictly monotone.

For $X=Y$, enumerate each bad rank $p$ and forbid $X=p$, which is equivalent to the 2-CNF clause $\neg(X\ge p)\lor(X\ge p+1)$. Constant-side inequalities likewise yield unary threshold restrictions. Doing this for every order and chain inequality gives a 2-CNF formula of size polynomial in $N$ and the number of rank variables and constraints. A satisfying assignment yields integral ranks and therefore actual chords. The strict rank constraints ensure no duplicate selection, and Lemma~\ref{lem:certificate} guarantees domination. Conversely, any realization of the fixed branch assigns ranks satisfying precisely these clauses.
\end{proof}
\begin{figure}[htb]
\centering
\includegraphics[width=0.47\textwidth]{quadrants.pdf}
\caption{The four forbidden quadrants associated with a violating rank pair $(p,q)$ for $f(X)\le g(Y)+a$. Up and down arrows indicate nondecreasing and nonincreasing functions, respectively. Each shaded quadrant, including its boundary within the rank domain, is excluded by the displayed 2-CNF clause.}
\label{fig:quadrants}
\end{figure}

\subsection{The complete algorithm and analysis}\label{sec:algorithm}
We now combine the results of the preceding sections to obtain our FPT algorithm for MDS on bipartite circle graphs. After constructing the anchor decomposition, the algorithm enumerates all possible multiplicity vectors and covering certificates. For each combination, it constructs and solves the corresponding 2-SAT instance. If the instance is satisfiable, the algorithm reconstructs a dominating set of size at most $k$. Otherwise, it proceeds to the next combination. The complete algorithm is given in Algorithm~\ref{alg:main}.

\begin{algorithm}[htb]
\caption{\textsc{Parameterized-Dominating-Set}$(G,k)$}\label{alg:main}
\begin{algorithmic}[1]
\STATE Select and remove all isolated vertices, adjusting $k$; reject if $k<0$ and return the isolates if no vertices remain.
\STATE Compute optimal one-sided sets up to budget $k$ by Theorem~\ref{thm:budget}; reject if either exceeds $k$, otherwise let $A$ be their union.
\IF{$|A|\le k$} \STATE \RETURN $A$ together with the removed isolates \ENDIF
\STATE Form endpoint blocks and all nonempty monochromatic bundles.
\STATE Precompute the domination traces between bundles.
\FOR{each total $0\le d\le k$ and multiplicity vector $(a_S)_{S\in\calB}$ satisfying $0\le a_S\le |S|$ and $\sum_{S\in\calB}a_S=d$}
  \STATE Check anchor bundles and skip this vector if any is undominated.
  \STATE Introduce ordered rank variables $X_{S,1},\ldots,X_{S,a_S}$.
  \STATE Add the rank-order inequalities $X_{S,\ell}+1\le X_{S,\ell+1}$.
  \FOR{each combination of target-bundle coverage certificates}
    \STATE Encode all rank-order and covering-certificate conditions as 2-CNF $F$.
    \IF{$F$ is satisfiable}
      \STATE Reconstruct selected chords from the rank assignment.
      \STATE Verify domination and \RETURN the selected chords plus isolates.
    \ENDIF
  \ENDFOR
\ENDFOR
\STATE \RETURN \textsc{No}.
\end{algorithmic}
\end{algorithm}

\paragraph{Running time.}
All source-target traces can be computed in $O(N^2)$ time by testing pairs of chords and recording the endpoints of the resulting rank intervals, using Lemma~\ref{lem:trace}. A branch contains at most $k$ rank variables and $O(k)$ order and certificate inequalities. For an inequality $f(X)\le g(Y)+a$ with distinct variables, reverse the domain orders if necessary so that unfavorable ranks increase in $X$ and decrease in $Y$. The violating pairs form a monotone region. It is sufficient to exclude its minimal unfavorable pairs; these lie on a monotone staircase and are at most $\min\{M_X,M_Y\}$ in number. A simultaneous scan of the two ordered rank domains computes this boundary in $O(M_X+M_Y)$ time. The threshold chain for each variable and the unary or same-variable conditions also have linear size in its domain. Thus, the 2-CNF construction and solution take $O(kN)$ time per branch. Computing the actual set of chords and checking its domination by scanning all $N$ chords against the at most $k$ selected chords also takes $O(kN)$ time.

Summed over $d\le k$, the number of multiplicity vectors is at most $2^{6k}$ by Section~\ref{sec:branching}. The certificate count is at most $2^{13k}$ per vector by Lemma~\ref{lem:certificate}. Their product is at most $2^{19k}$. All work per branch, including finding the extremal candidates from the selected bundles and evaluating the rank-independent full traces, is $O(kN)$, since $b=O(k)$ and $k\le N$. The anchor computation takes $O((k+1)N^2)$ time. Combining these bounds yields the following theorem.

\begin{theorem}\label{thm:fpt}
Let $G$ be a bipartite circle graph on $N$ vertices, and let $k\ge 0$. One can decide whether $G$ has a dominating set of size at most $k$ and construct such a set when one exists in deterministic time $O((k+1)N^2+2^{19k}kN)$ given a chord representation.
\end{theorem}
\begin{proof}
If only $G$ is given, a chord model can be computed in polynomial time; the displayed explicit bound is for a supplied representation. Since two crossing chords are adjacent, coloring the chords by the bipartition of $G$ makes each color class non-crossing.
Use the anchor and reject/accept tests, then form the $O(k)$ bundles by Lemma~\ref{lem:bundles}. Enumerate the $2^{O(k)}$ multiplicity vectors. For each of the $O(k)$ target bundles, guess its certificate as in Lemma~\ref{lem:certificate}; taken over all targets, the branching factor is $2^{O(k)}$. Solve the corresponding polynomial-size 2-SAT instance of Lemma~\ref{lem:2sat}. A successful branch gives an actual dominating set of size at most $k$, whose validity can additionally be checked directly. Conversely, any dominating set of size at most $k$ fixes a guessed multiplicity vector and feasible certificates by Lemma~\ref{lem:certificate}, so at least one branch succeeds. Multiplying the two single-exponential factors and polynomial-time checking yields the result.
\end{proof}

\paragraph{Optimization.}
The explicit dependence on the optimum can be preserved without doubling the branching budget. First, remove all isolated vertices, retaining them in the final solution. Let $p$ denote the optimum size for the remaining graph, so $p\le\OPT$, where $\OPT$ is the optimum for the original graph. If the remaining graph is empty, return the isolated vertices. Compute the two optimum one-sided sets $R$ and $B$ once using Theorem~\ref{thm:budget}, with successive budgets $0,1,2,4,\ldots$ (capped at the number of candidates). By Lemma~\ref{lemma:approx}, each optimum is at most $p$, and the geometric sum of the budgets gives a total time of $O((p+1)N^2)$. Let $A=R\cup B$; then $\lceil |A|/2\rceil\le p\le |A|$.

Form the anchor decomposition and precompute the traces once in $O(N^2)$ time. Try budgets $k=\lceil |A|/2\rceil,\ldots,|A|$ in increasing order, reusing $R,B,A$ and the precomputed data. At each budget, reject immediately if either $|R|>k$ or $|B|>k$. If $|A|\le k$, return $A$. Otherwise, run the multiplicity and certificate search of Algorithm~\ref{alg:main}. The first successful budget is $p$, by the correctness of the decision algorithm. For every attempted budget, the anchor has size at most $2k$, so the branching bound remains valid. The total branching time is
\[
 O\!\left(N\sum_{k=\lceil|A|/2\rceil}^{p} 2^{19k}k\right)
 = O(2^{19p}pN).
\]
Adding the isolated vertices back, the exact optimization algorithm runs in
\[
 O\bigl((\OPT+1)N^2+2^{19\OPT}\OPT N\bigr).
\]

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Bounded Nesting Depth}\label{sec:nesting}
We now consider a tractable subclass of bipartite circle graphs defined by the nesting structure of one of the two color classes. The \emph{nesting depth} of a color class is the maximum number of its intervals that share a common point. The following observation bounds the treewidth of the graph in terms of this parameter.

\begin{observation}\label{obs:depth}
Let $G$ be a bipartite circle graph given by an interval model with $N$ intervals, in which one of the color classes has nesting depth at most $d$. Then, the treewidth of $G$ is at most $3d$, and a minimum dominating set of $G$ can be computed in $2^{O(d)}\cdot N^{O(1)}$ time.
\end{observation}
\begin{proof}
The case $N\le1$ is immediate. Assume, without loss of generality, that the red intervals have a nesting depth of at most $d$ and that $N\ge2$. Consider the $2N$ endpoints as the vertices of a convex polygon, in their order along $L$. The blue intervals correspond to pairwise non-crossing sides and diagonals of the polygon. Thus, there is a triangulation of the polygon that contains all of them. We construct a tree decomposition of $G$ whose tree is the dual tree of the triangulation. The bag of a triangle $\Delta$ contains each red interval that contains at least one vertex of $\Delta$, and each blue interval that corresponds to a side of $\Delta$. Since the endpoints are distinct, at most one side of $\Delta$ corresponds to a blue interval. Hence, each bag contains at most $3d+1$ intervals.

The triangles whose bags contain a given blue interval are the one or two triangles incident to its side or diagonal. The triangles whose bags contain a given red interval are those incident to a set of consecutive vertices of the polygon. The triangles incident to a single vertex form a connected subtree, and the subtrees of two consecutive vertices share the triangle incident to the polygon side between them. Thus, each interval appears in a connected subtree. Finally, if a red interval intersects a blue interval $b$, then it contains an endpoint of $b$, and both intervals are in the bag of each triangle incident to $b$. The triangulation, its dual tree, and the bags can all be constructed in polynomial time. The running time follows from the standard dynamic programming algorithm for dominating set on graphs of bounded treewidth~\cite{Cygan2015}.
\end{proof}

In particular, the problem can be solved in polynomial time when one of the two color classes contains no nested intervals.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Concluding Remarks}
We proved NP-completeness of the decision problem on bipartite circle graphs, established a $2$-approximation in $O((\OPT+1)N^2)$ time and an EPTAS, and provided an exact single-exponential parameterized algorithm. The budget-sensitive one-sided algorithm improves the polynomial term of the latter. We also identified a tractable subclass in which one color class has a bounded nesting depth.

Since Corollary~\ref{cor:fptas} rules out an FPTAS unless $\mathrm{P}=\mathrm{NP}$, the EPTAS of Theorem~\ref{thm:eptas} achieves the strongest possible type of approximation scheme. Nevertheless, obtaining an EPTAS with an explicit single-exponential or otherwise practical dependence on $1/\eps$ remains an open problem.

Several other directions remain open: obtaining an unconditional quadratic-time algorithm for one-sided domination; improving the dependence on $k$ in the exact algorithm; polynomial kernels and conditional lower bounds; and extensions to weighted or other variants of domination. The FPT decomposition has only $O(k)$ bundles, but a bundle can contain arbitrarily many chords, so it does not directly imply a polynomial kernel.

\bibliographystyle{plainurl}
\bibliography{ref}

\end{document}